\documentclass[11pt]{article}
\usepackage{float}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
  \definecolor{publink}{rgb}{0.10,0.20,0.55}
  \definecolor{pubcite}{rgb}{0.00,0.40,0.20}
  \hypersetup{colorlinks=true,linkcolor=publink,urlcolor=publink,citecolor=pubcite,linktoc=page}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns}

\theoremstyle{plain}

\DeclareMathOperator{\pf}{pf}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\newcommand{\Pt}{\tilde P}                      
\newcommand{\Mcal}{\mathcal M}                  
\newcommand{\Ecal}{\mathcal E}                  
\newcommand{\Kmat}{\mathbf K}                   
\newcommand{\Kfull}{\mathbf K_{\mathrm{full}}}  
\newcommand{\Rsym}{R^{\mathrm{sym}}}            
\newcommand{\np}{\mathrm{np}}                   
\newcommand{\Id}{\mathit{Id}}                   
\newcommand{\sg}{\mathrm{sg}}                   

\newcommand{\PI}[1]{\cite[#1]{PartI}}           

\title{The Alon--Tarsi conjecture at the orders $p + 7$ up to $344$}
\author{Nils Juenemann\\ {\small\href{mailto:arxiv@nilsjuenemann.de}{\texttt{arxiv@nilsjuenemann.de}}}}
\date{December 5, 2026}
\hypersetup{pdftitle={The Alon-Tarsi conjecture at the orders p + 7 up to 344},pdfauthor={Nils Juenemann}}

\begin{document}
\maketitle

\begin{abstract}
Let $D_n$ be the coefficient of $\prod_{i,j=1}^n x_{ij}$ in $\det(X)^n$; the Alon--Tarsi conjecture states that $D_n \ne 0$ for
even $n$. I prove the conjecture at the ten orders $n = p + 7$ with $113 \le p \le 337$ that were not covered before: $120$,
$146$, $188$, $206$, $218$, $248$, $290$, $300$, $324$ and $344$. The proof evaluates the criterion of a companion paper for
the orders $p + m$. For eight indices the non-pair variables of the underlying pairing can be integrated out in closed form;
this replaces the source of the criterion by a fixed polynomial $P^*$ with integer coefficients and gives
$D_{p+7}/p^3 \equiv 720^2\, W_p(P^*)/Z_4 \pmod p$ for every prime $p > 7$, with an explicit functional $W_p$ with integer weights
and $Z_4 = 3009871872000$. Evaluating $P^*$ modulo $p$ by a closed point formula, reconstructing its radial symmetrisation by interpolation under proved
degree bounds and applying $W_p$ shows that $D_n/p^3$ is a $p$-adic unit for the ten orders; for instance
$D_{120}/113^3 \equiv 100 \pmod{113}$.
\end{abstract}

\section{Introduction}\label{sec:introduction}

\subsection{Background}\label{subsec:background}

The sign of a Latin square is the product of the signs of its rows and columns read as
permutations, and the Alon--Tarsi conjecture \cite{AT} states that for even $n$ the numbers of Latin squares
of order $n$ with sign $+1$ and with sign $-1$ differ; the survey \cite{FM} and \PI{Section~1.1} describe its background.
As in \cite[Section~1]{AT26} I use the form
\[
  D_n = [x_{11} x_{12} \cdots x_{nn}] \det(X)^n,
\]
so that $L_n^e - L_n^o = (-1)^{\binom n2} D_n$ by Janssen's identity \cite[Theorem~3.2]{Janssen}, and the conjecture for even $n$ is $D_n \ne 0$. It is
known for $n = p \pm 1$ with $p$ an odd prime \cite[Theorem~3.2]{Glynn}, \cite[Theorem~9]{Drisko97}, and for $n = p + 3$ and
$n = p + 5$ for large ranges of primes \cite{AT26}; after \cite[Corollary~8.1]{AT26}, $120$ was the smallest even order for which it
was open.

For $n = p + m$ with odd $m$ and $3 \le m < p$ the number $D_n$ is divisible by $p^3$ \cite[Corollary~3.7]{SW12}; here and
below $v_p$ is the exponent of the largest power of $p$ dividing an integer. By a result of Goel \cite[Theorem~A]{Goel}, for even
$n \ge 8$ a congruence modulo a divisor of $(n!)^3$ can prove the conjecture at order $n$ only when $n - 1$ is prime; the residue
of $D_n/p^3$ modulo $p$ is a congruence modulo $p^4$, which does not divide $(n!)^3$ for $p < n < 2p$. In the companion paper \cite{PartI} I proved a
criterion for these orders: $D_{p+m}/p^3 \bmod p$ is a finite sum of factorials times the coefficients of a power series
$\Phi_m$ with integer coefficients, which does not depend on $p$ \PI{Theorem~2.6}, and these coefficients can be computed from a
\emph{source} $C_m$ modulo $p$ \PI{Theorem~6.3}. Both come from a pairing of \cite{AT26} with $2^{m+1} - 1$ variables on each
side. This paper evaluates the criterion for
$m = 7$, the eight-index pairing that the concluding remarks of \cite{AT26} call ``the next challenge''.

\subsection{Results}\label{subsec:results}

The main result rests on exact computations.

\begin{theorem}\label{thm:order-120}
For the following ten pairs $(p, n)$ with $n = p + 7$, the number $D_n/p^3$ is an integer with the stated residue modulo $p$:
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{l*{10}{r}}
\toprule
$n$ & $120$ & $146$ & $188$ & $206$ & $218$ & $248$ & $290$ & $300$ & $324$ & $344$\\
$p$ & $113$ & $139$ & $181$ & $199$ & $211$ & $241$ & $283$ & $293$ & $317$ & $337$\\
$D_n/p^3 \bmod p$ & $100$ & $12$ & $160$ & $44$ & $45$ & $40$ & $198$ & $118$ & $57$ & $152$\\
\bottomrule
\end{tabular}
\end{center}
Hence $v_p(D_n) = 3$, and the Alon--Tarsi conjecture holds for these ten orders.
\end{theorem}

Together with the families $p \pm 1$, $p + 3$ and $p + 5$, these results cover all even $n < 400$ except $122$, $124$, $208$, $220$,
$302$, $304$, $326$ and $328$. Figure~\ref{fig:coverage} shows which family
covers each even order up to $400$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  x=0.98cm, y=-0.43cm,
  cell/.style={draw=black!55, thin, minimum width=0.9cm, minimum height=0.36cm, inner sep=0pt, anchor=center},
  cD/.style={cell, fill=blue!10},
  cG/.style={cell, pattern=north east lines, pattern color=blue!30},
  c3/.style={cell, fill=orange!35},
  c5/.style={cell, fill=red!60!black!30},
  c7/.style={cell, fill=green!45!black!35, draw=black, line width=1.2pt, font=\scriptsize\bfseries\boldmath},
  cO/.style={cell, fill=black, text=white, font=\scriptsize\bfseries\boldmath}]
  \foreach \j/\r/\n/\s in {1/0/4/cD, 2/0/6/cD, 3/0/8/cD, 4/0/10/cG, 5/0/12/cD, 6/0/14/cD, 7/0/16/cG, 8/0/18/cD, 9/0/20/cD, 0/1/22/cG, 1/1/24/cD, 2/1/26/c3, 3/1/28/cG, 4/1/30/cD, 5/1/32/cD, 6/1/34/c3, 7/1/36/cG, 8/1/38/cD, 9/1/40/cG, 0/2/42/cD, 1/2/44/cD, 2/2/46/cG, 3/2/48/cD, 4/2/50/c3, 5/2/52/cG, 6/2/54/cD, 7/2/56/c3, 8/2/58/cG, 9/2/60/cD, 0/3/62/cD, 1/3/64/c3, 2/3/66/cG, 3/3/68/cD, 4/3/70/cG, 5/3/72/cD, 6/3/74/cD, 7/3/76/c3, 8/3/78/cG, 9/3/80/cD, 0/4/82/cG, 1/4/84/cD, 2/4/86/c3, 3/4/88/cG, 4/4/90/cD, 5/4/92/c3, 6/4/94/c5, 7/4/96/cG, 8/4/98/cD, 9/4/100/cG, 0/5/102/cD, 1/5/104/cD, 2/5/106/cG, 3/5/108/cD, 4/5/110/cD, 5/5/112/cG, 6/5/114/cD, 7/5/116/c3, 8/5/118/c5, 9/5/120/c7, 0/6/122/cO, 1/6/124/cO, 2/6/126/cG, 3/6/128/cD, 4/6/130/cG, 5/6/132/cD, 6/6/134/c3, 7/6/136/cG, 8/6/138/cD, 9/6/140/cD, 0/7/142/c3, 1/7/144/c5, 2/7/146/c7, 3/7/148/cG, 4/7/150/cD, 5/7/152/cD, 6/7/154/c3, 7/7/156/cG, 8/7/158/cD, 9/7/160/c3, 0/8/162/cG, 1/8/164/cD, 2/8/166/cG, 3/8/168/cD, 4/8/170/c3, 5/8/172/cG, 6/8/174/cD, 7/8/176/c3, 8/8/178/cG, 9/8/180/cD, 0/9/182/cD, 1/9/184/c3, 2/9/186/c5, 3/9/188/c7, 4/9/190/cG, 5/9/192/cD, 6/9/194/cD, 7/9/196/cG, 8/9/198/cD, 9/9/200/cD, 0/10/202/c3, 1/10/204/c5, 2/10/206/c7, 3/10/208/cO, 4/10/210/cG, 5/10/212/cD, 6/10/214/c3, 7/10/216/c5, 8/10/218/c7, 9/10/220/cO, 0/11/222/cG, 1/11/224/cD, 2/11/226/cG, 3/11/228/cD, 4/11/230/cD, 5/11/232/cG, 6/11/234/cD, 7/11/236/c3, 8/11/238/cG, 9/11/240/cD, 0/12/242/cD, 1/12/244/c3, 2/12/246/c5, 3/12/248/c7, 4/12/250/cG, 5/12/252/cD, 6/12/254/c3, 7/12/256/cG, 8/12/258/cD, 9/12/260/c3, 0/13/262/cG, 1/13/264/cD, 2/13/266/c3, 3/13/268/cG, 4/13/270/cD, 5/13/272/cD, 6/13/274/c3, 7/13/276/cG, 8/13/278/cD, 9/13/280/cG, 0/14/282/cD, 1/14/284/cD, 2/14/286/c3, 3/14/288/c5, 4/14/290/c7, 5/14/292/cG, 6/14/294/cD, 7/14/296/c3, 8/14/298/c5, 9/14/300/c7, 0/15/302/cO, 1/15/304/cO, 2/15/306/cG, 3/15/308/cD, 4/15/310/cG, 5/15/312/cD, 6/15/314/cD, 7/15/316/cG, 8/15/318/cD, 9/15/320/c3, 0/16/322/c5, 1/16/324/c7, 2/16/326/cO, 3/16/328/cO, 4/16/330/cG, 5/16/332/cD, 6/16/334/c3, 7/16/336/cG, 8/16/338/cD, 9/16/340/c3, 0/17/342/c5, 1/17/344/c7, 2/17/346/cG, 3/17/348/cD, 4/17/350/cD, 5/17/352/cG, 6/17/354/cD, 7/17/356/c3, 8/17/358/cG, 9/17/360/cD, 0/18/362/c3, 1/18/364/c5, 2/18/366/cG, 3/18/368/cD, 4/18/370/c3, 5/18/372/cG, 6/18/374/cD, 7/18/376/c3, 8/18/378/cG, 9/18/380/cD, 0/19/382/cG, 1/19/384/cD, 2/19/386/c3, 3/19/388/cG, 4/19/390/cD, 5/19/392/c3, 6/19/394/c5, 7/19/396/cG, 8/19/398/cD, 9/19/400/cG}
    {\node[\s] at (\j,\r) {$\n$};}
  \begin{scope}[shift={(10.25,2)}, every node/.style={anchor=west}]
    \node[cD, anchor=center] at (0,0) {}; \node at (0.5,0) {$n-1$ prime (Drisko)};
    \node[cG, anchor=center] at (0,1.5) {}; \node at (0.5,1.5) {$n+1$ prime (Glynn)};
    \node[c3, anchor=center] at (0,3) {}; \node at (0.5,3) {$n = p+3$ \cite{AT26}};
    \node[c5, anchor=center] at (0,4.5) {}; \node at (0.5,4.5) {$n = p+5$ \cite{AT26}};
    \node[c7, anchor=center] at (0,6) {}; \node at (0.5,6) {$n = p+7$ (Theorem~\ref{thm:order-120})};
    \node[cO, anchor=center] at (0,7.5) {}; \node at (0.5,7.5) {not covered};
  \end{scope}
\end{tikzpicture}

\caption{The even orders $4 \le n \le 400$, each marked by the first family that covers it ($n - 1$ or $n + 1$ prime
\cite{Drisko97, Glynn}, $n = p + 3$ or $p + 5$ \cite{AT26}, and the ten orders of Theorem~\ref{thm:order-120}, framed). The eight
black cells are the orders not covered.}
\label{fig:coverage}
\end{figure}

For $m = 7$ the source can be replaced by a polynomial $P^* \in \Z[t, u, r_1, \dots, r_4]$, independent of $p$: it is the part of
the eight-index pairing that remains after all variables except the $28$ pair variables have been integrated out, written
in four radii. Theorem~\ref{thm:uniform-precise} gives $D_{p+7}/p^3 \equiv 720^2\, W_p(P^*)/Z_4 \pmod p$ with
$Z_4 = 3009871872000$ and an explicit functional $W_p$ with integer weights. Theorem~\ref{thm:order-120} follows from this and the
values $W_p(P^*) \ne 0$ for the ten primes (Section~\ref{sec:proof-main}).

\subsection{The idea}\label{subsec:idea}

For eight indices every row of the pairing without singletons is at most quadratic in the variables of the blocks of size
at least $3$, because three such blocks do not fit into eight indices. Hence the elimination can be done in closed form:
the whole index set and the seven-element blocks give scalar factors, the even blocks Gaussian and the odd blocks
Grassmann Gaussian integrals, and the singletons enter through finitely many insertions. After normalisation by explicit
powers of $\beta = 1 + 36 z$ the result is the polynomial $P^*$, and the exponential factors left outside are absorbed into a
power series with integer coefficients, to which the criterion of \cite{PartI} applies, so $P^*$ modulo $p$ suffices. The same elimination, carried out at a single point while the singletons
are still present, gives a closed point formula. I evaluated it modulo $p$ at about one million points and reconstructed
the radial symmetrisation of $P^*$ modulo $p$, which is all that $W_p$ needs, by interpolation under proved degree bounds.

Section~\ref{sec:part-one} fixes the notation of \cite{PartI}, Section~\ref{sec:prefactor} carries out the elimination and proves
the criterion for $p + 7$, Section~\ref{sec:proof-main} proves Theorem~\ref{thm:order-120}, and Appendix~\ref{sec:computing} gives the
point formula and the computation; Figure~\ref{fig:pipeline} shows how the parts fit together.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[
  font=\footnotesize,
  box/.style={draw=black!60, rounded corners=2pt, align=center, text width=2.45cm, minimum height=1.15cm, inner sep=3pt},
  proof/.style={box, fill=blue!7},
  comp/.style={box, fill=orange!12},
  arr/.style={-{Stealth[length=2.2mm]}, thick, black!70},
  node distance=0.42cm]
  \node[proof] (pair) {pairing for eight indices \PI{Theorem~2.3}};
  \node[proof, right=of pair] (elim) {elimination of the \mbox{non-pair} variables (Sections~\ref{subsec:whole-and-seven-blocks}--\ref{subsec:exact-mask-kernels})};
  \node[proof, right=of elim] (pstar) {$P^* \in \Z[t, u, r]$, bounds\\ (Proposition~\ref{prop:prefactor}, \ref{prop:degree-bounds})};
  \node[proof, right=of pstar] (hser) {$H_{P^*} = Z_4 \Phi_7$\\ (Theorem~\ref{thm:moment-identity})};
  \node[proof, right=of hser] (crit) {criterion with $W_p$\\ (Theorem~\ref{thm:uniform-precise}, \PI{Theorem~2.6})};
  \node[comp, below=1.05cm of elim] (point) {point formula modulo $p$ (Theorem~\ref{thm:point-formula})};
  \node[comp, right=of point] (interp) {interpolation of $R_d^{\mathrm{sym}}$ on a grid (Section~\ref{subsec:points})};
  \node[comp, right=of interp] (contr) {contraction with radial moments (Section~\ref{sec:radial-moments})};
  \node[comp, right=of contr] (res) {$W_p(P^*) \ne 0$ for ten primes, Theorem~\ref{thm:order-120}};
  \draw[arr] (pair) -- (elim);
  \draw[arr] (elim) -- (pstar);
  \draw[arr] (pstar) -- (hser);
  \draw[arr] (hser) -- (crit);
  \draw[arr] (elim) -- (point);
  \draw[arr] (point) -- (interp);
  \draw[arr] (interp) -- (contr);
  \draw[arr] (contr) -- (res);
  \draw[arr] (pstar) -- (interp);
  \draw[arr] (crit) -- (res);
  \node[anchor=east, font=\footnotesize\itshape, black!70] at ([xshift=-0.15cm]point.west) {computation};
  \node[anchor=south west, font=\footnotesize\itshape, black!70] at ([yshift=0.08cm]pair.north west) {proof};
\end{tikzpicture}
}
\caption{The structure of the paper. The top row is proved (Section~\ref{sec:prefactor} with \cite{PartI}); the bottom row is the
computation of Appendix~\ref{sec:computing}, which evaluates the same polynomial $P^*$ and is checked by the controls of
Section~\ref{subsec:controls}.}
\label{fig:pipeline}
\end{figure}

\section{Notation}\label{sec:part-one}

I use the notation of \cite{PartI} with $m = 7$, $r = 4$ and $I = \{0, 1, \dots, 7\}$, and write $z = tu$ and $A(N) = A_6(N, 1)$
for the signed count of Latin rectangles of \cite[Section~7.1]{AT26}. The polynomials $\Pt$, $Q$ and $P = P_{(0)}$ and the
pairing $\langle \cdot, \cdot \rangle$ on normal monomials are those of \PI{Section~2.2}; the left argument is written in the
variables $z_B$, the right one in $z'_B$. Pair variables, high bosons, high fermions, singletons, the canonical layer
$Y = \Lambda(\mathbf r)$ with $\lambda_i = r_i^2$ and $T = r_1 r_2 r_3 r_4$, and the rows of $\Pt$ and $Q$ on it are as in
\PI{Section~2.4}. The partial pairing $\langle \cdot, \cdot \rangle_\np$ and the kernels $K_L = \langle e^{tL}, e^{uQ} \rangle_\np$ and
$K^{(i)} = K_{P_{(i)}}$ are those of \PI{Section~3}, and $e_1, \dots, e_4$, $R_4$, $Z_4$ and $\mathcal M_4 = Z_4 R_4$ those of
\PI{Section~4 and Lemma~4.3}. By \PI{Lemma~5.1} the source $C_7$ satisfies
\[
  K^{(0)}(t, u; \Lambda(\mathbf r), \Lambda(\mathbf r)) = \exp\bigl( 5040\, tu + tu\, g_7 + (u - t) T \bigr)\, C_7, \qquad g_7 = -120 e_1 + 6 e_2.
\]
The elimination in Section~\ref{sec:prefactor} produces the following factors, which are used throughout:
\[
  \beta = 1 + 36z, \qquad \kappa = (1 - 72z)/\beta, \qquad h = 1 - 48z, \qquad \omega = 1 - 720z.
\]

\section{The orders \texorpdfstring{$p + 7$}{p + 7}: eliminating the large blocks}\label{sec:prefactor}

On the canonical layer all non-pair variables can be integrated out. The result is a polynomial
$P^* \in \Z[t, u, r_1, \dots, r_4]$ with
\begin{equation}\label{eq:source-prefactor}
  C_7 = \exp\Bigl( -\frac{216\, z^2 e_2}{\beta} - \frac{108\, z\, (u - t)\, T}{\beta} \Bigr)\, \beta^{-49}\, P^*,
\end{equation}
This identity follows from \PI{Lemma~5.1} and Proposition~\ref{prop:prefactor}(a), since $z g_7 = -120 z e_1 + 6 z e_2$. The
polynomial $P^*$ has integer coefficients and charges $|a - b| \le 7$.

A polynomial $P \in \Q[t, u, r_1, \dots, r_4]$ is \emph{charge balanced} if every monomial $t^a u^b r^\gamma$ satisfies
$\gamma_i \ge |a - b|$ and $\gamma_i \equiv a + b \pmod 2$ for $i = 1, \dots, 4$, as the source does \PI{Lemma~5.1}; equivalently, it is a
combination of the monomials $t^a u^b T^{|a-b|} \lambda^\alpha$ with $\alpha \in \N^4$. It has \emph{shift band $7$} if moreover
$|a - b| \le 7$ in every monomial.

With $(m_1, \dots, m_8) = (1, -1, 2, -6, 24, -120, 720, -5040)$, the coefficient $-\prod m_{|B|}$ of $s(\tau) z^\tau$ in $\Pt$
is, for the partition types that occur below:
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{l*{10}{c}}
\toprule
type & $8$ & $7{+}1$ & $6{+}2$ & $6{+}1{+}1$ & $5{+}3$ & $4{+}4$ & $4{+}2{+}2$ & $3{+}3{+}2$ & $3{+}3{+}1{+}1$ & $2{+}2{+}2{+}2$\\
in $\Pt$ & $5040$ & $-720$ & $-120$ & $120$ & $-48$ & $-36$ & $6$ & $4$ & $-4$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}
There are $28$ pair variables, $70 + 28$ high bosons (four- and six-element sets), $56 + 56$ high fermions (three- and
five-element sets) and eight singletons.

\subsection{The whole block and the seven-element blocks}\label{subsec:whole-and-seven-blocks}

For $M \subseteq \{1, \dots, 7\}$ let $\theta_M$ be the product of the $\theta_{\{a\}}$, $a \in M$, in increasing order.
Let $P_c$ be $P$ with the variable $y_I$ of the whole index set, the eight seven-block variables and
$\theta_0$ set to zero, and $Q_c$ the same for $Q$. For a polynomial in the variables, its \emph{exact mask $M$
part} is the sum of its normal monomials whose singleton part is $\theta_M$ (on the right side,
$\theta'_M$). For two power series $f$, $h$ let $\langle f, h \rangle_M$ be the partial pairing restricted to exact mask
$M$ on both sides, and put
\[
  C_M(t, u; Y, Y') = \langle e^{t P_c}, e^{u Q_c} \rangle_M.
\]

\begin{lemma}\label{lem:whole-seven-blocks}
$K^{(0)}(t, u; Y, Y') = e^{5040 z} \sum_{M \subseteq \{1,\dots,7\}} \omega^{7-|M|}\, C_M(t, u; Y, Y')$.
\end{lemma}

\begin{proof}
The factor $e^{5040 z}$ of the whole block is that of \PI{Lemma~5.1}; let $P_1$ be $P$ without this row.
For $i \in \{1, \dots, 7\}$ let $\eta_i$ be the variable of the seven-element set $I \setminus \{i\}$; it
occurs only in the type $7+1$ term, which is $-720\, s_i \theta_i \eta_i$ in $P$ and $s_i \theta_i \eta_i$ in $Q$
($s_i = \pm 1$). The variable $\eta_0$ occurs only together with $\theta_0$, which is absent from
$P$, so it pairs to zero, and $\theta_0$ may be removed from $Q$. The products $\theta_i \eta_i$ are even and
square to zero, so $e^{tP_1} = e^{t P_2} \prod_i (1 - 720\, t s_i \theta_i \eta_i)$ with $P_2$ free of the $\eta_i$, and similarly on the
right. Since $\eta_i$ occurs nowhere else, a nonzero pairing uses $\theta_i \eta_i$ on both sides or on
neither, and if it uses it, $\theta_i$ occurs nowhere else on either side. For an even monomial $a$ in
variables disjoint from those of the normal monomials $x$, $x'$, one has $\langle ax, ax' \rangle = \langle a, a \rangle \langle x, x' \rangle$ (the
reordering signs agree on both sides), and $\langle \theta_i \eta_i, \theta_i \eta_i \rangle = 1$. The pairing is
the sum over $S \subseteq \{1, \dots, 7\}$ of $(-720 z)^{|S|}$ times the pairing of $e^{tP_c}$, $e^{uQ_c}$ with $\theta_i$,
$i \in S$, set to zero. Splitting the latter by exact masks $M$ (disjoint from $S$) and summing
$(-720z)^{|S|}$ over $S \subseteq \{1, \dots, 7\} \setminus M$ gives $(1 - 720z)^{7-|M|}$.
\end{proof}

\subsection{Three Gaussian lemmas}\label{subsec:gaussian-lemmas}

The first and the third lemma are formal versions of Wick's theorem for bosonic and for fermionic Gaussian integrals
(compare \cite[Theorems~A.3 and~A.15]{CSS}), and the second writes the pairing of odd variables as a Grassmann--Berezin
integral \cite[Section~A.4]{CSS}. Their proofs are standard computations; they are given in
Appendix~\ref{sec:gaussian-proofs}.

\begin{lemma}\label{lem:bosonic-gaussian}
Let $R$ be a commutative $\Q$-algebra which is complete with
respect to an ideal $\Id$ (below: power series in $t$, $u$ over a polynomial ring, $\Id = (t, u)$). Let
$w = (w_1, \dots, w_n)$ and $w'$ be even variables, $Z = (w, w')$, and let $C_b$ be the $R$-linear map with
$C_b(w^\alpha w'^\beta) = [\alpha = \beta]\, \alpha!$. Let $K$ be a symmetric $2n \times 2n$ matrix and $\ell$ a
vector of length $2n$, both with entries in $\Id$, and $J = \begin{psmallmatrix} 0 & I_n\\ I_n & 0 \end{psmallmatrix}$. Put
$\Sigma = (I - JK)^{-1} J$ (a symmetric matrix) and $\mu = \Sigma \ell$. For a polynomial $G(Z)$ let
$E[G]$ be given by Wick's rule,
\[
  E[Z_{c_1} \cdots Z_{c_k}] = \sum \prod_{\text{matched } i, i'} \Sigma_{c_i c_{i'}} \prod_{\text{unmatched } i} \mu_{c_i},
\]
the sum over the partial matchings of $\{1, \dots, k\}$. Then
\[
  C_b\bigl( \exp(\ell^T Z + \tfrac12 Z^T K Z)\, G(Z) \bigr) = \det(I - JK)^{-1/2} \exp(\tfrac12 \ell^T \Sigma \ell)\, E[G],
\]
where $\det(I - JK)^{-1/2}$ is the square root with constant term $1$.
\end{lemma}

The odd variables are handled by a Berezin form of the pairing. For a polynomial $g$ in Grassmann
variables with homogeneous parts $g_k$ of degree $k$ put
\[
  \rho(g) = \sum_k (-1)^{k(k-1)/2} g_k .
\]
On even elements $\rho$ multiplies the part of degree $2q$ by $(-1)^q$ and is a ring homomorphism.

\begin{lemma}\label{lem:berezin}
Let $x_1, \dots, x_n$ and $y_1, \dots, y_n$ be anticommuting variables, and let $f$, $g$ be polynomials in
$n$ Grassmann variables. Then
\[
  \langle f, g \rangle = (-1)^{n(n-1)/2}\, [x_1 \cdots x_n y_1 \cdots y_n]\, f(x)\, \rho(g)(y) \prod_{a=1}^n (1 + x_a y_a),
\]
where $[\,\cdot\,]$ denotes the coefficient of the monomial in the indicated order. Moreover, for every
subset $M$ of $\{1, \dots, n\}$ and every scalar $c$,
\begin{equation}\label{eq:berezin-mask}
  (-1)^{n(n-1)/2}\, [x_1 \cdots x_n y_1 \cdots y_n] \Bigl( c\, x_M y_M \prod_{a \notin M} x_a y_a \Bigr) = (-1)^{|M|(|M|-1)/2} c,
\end{equation}
where $x_M$, $y_M$ are the increasing products.
\end{lemma}

For Grassmann variables $\psi_0, \dots, \psi_{d-1}$ and an antisymmetric matrix $A$ put
$E(A) = \exp(\sum_{i<j} A_{ij} \psi_i \psi_j) = \sum_J \pf(A_J)\, \psi_J$ ($J$ of even size, $\psi_J$ increasing).

\begin{lemma}\label{lem:grassmann-gaussian}
Let $A$, $A'$ be antisymmetric $d \times d$ matrices over a
commutative ring, $\Mcal = \begin{psmallmatrix} A & 1_d\\ -1_d & -A' \end{psmallmatrix}$ ($1_d$ the identity matrix), and
$\sg_k = (-1)^{k(k-1)/2}$. For increasing index sets $K, L \subseteq \{0, \dots, d-1\}$ there is a sign
$\epsilon_{K,L} \in \{\pm 1\}$, depending only on $K$, $L$ and $d$, with
\[
  \langle \psi_K E(A), \psi'_L E(A') \rangle = \epsilon_{K,L} \pf\bigl( \Mcal \setminus (K, d + L) \bigr),
\]
where $\Mcal \setminus (K, d + L)$ is $\Mcal$ with the rows and columns $K$ and $d + L$ removed,
and the Pfaffian of an odd-sized matrix is $0$. In particular
$\langle E(A), E(A') \rangle = \sum_J \pf(A_J) \pf(A'_J) = \sg_d \pf(\Mcal)$.
\end{lemma}

\subsection{The singleton-free kernel on the canonical layer}\label{subsec:singleton-free-kernel}

Specialise the pair variables to the canonical layer, $Y = Y' = \Lambda(\mathbf r)$. This is a ring
homomorphism, and the partial pairing is linear over the pair variables, so it may be done before
the contraction. Write $w$ for the left high bosons ($w_B$, $|B| \in \{4, 6\}$), $\psi$ for the left high
fermions and $\theta$ for the left singletons, and primes on the right. The left core $P_c$ is then a sum of rows \PI{Section~2.4} whose blocks have
sizes $1, 3, 4, 5, 6$, with $\{0\}$ excluded as a singleton block. A row has $s$ singletons, $f$ high
fermions and $h$ high bosons, and its block sizes satisfy
\begin{equation}\label{eq:kind-count}
  s + 3 f_3 + 5 f_5 + 4 h_4 + 6 h_6 + 2 n_2 = 8, \qquad s + f \text{ even},
\end{equation}
where $f_3$, $f_5$ count the three- and five-element blocks, $h_4$, $h_6$ the four- and six-element ones,
and $n_2$ the pair blocks; $f = f_3 + f_5$ and $h = h_4 + h_6$. All degree and order counts below rest on
the following finite list.

\begin{lemma}\label{lem:singleton-rows}
The solutions of \eqref{eq:kind-count} with $1 \le s \le 7$ are the $13$ types
\begin{center}
\upshape
\begin{tabular}{rrrrrrlrr}
\toprule
$s$ & $f_3$ & $f_5$ & $h_4$ & $h_6$ & $n_2$ & type & $a_L$ & $a_R$\\
\midrule
1 & 0 & 1 & 0 & 0 & 1 & $1+5+2$ & 0 & 1\\
1 & 1 & 0 & 0 & 0 & 2 & $1+3+2+2$ & 0 & 1\\
1 & 1 & 0 & 1 & 0 & 0 & $1+3+4$ & 0 & 0\\
2 & 0 & 0 & 0 & 0 & 3 & $1+1+2+2+2$ & 0 & 2\\
2 & 0 & 0 & 0 & 1 & 0 & $1+1+6$ & 0 & 1\\
2 & 0 & 0 & 1 & 0 & 1 & $1+1+4+2$ & 0 & 1\\
2 & 2 & 0 & 0 & 0 & 0 & $1+1+3+3$ & 1 & 1\\
3 & 0 & 1 & 0 & 0 & 0 & $1+1+1+5$ & 1 & 2\\
3 & 1 & 0 & 0 & 0 & 1 & $1+1+1+3+2$ & 1 & 2\\
4 & 0 & 0 & 0 & 0 & 2 & $1^4+2+2$ & 1 & 3\\
4 & 0 & 0 & 1 & 0 & 0 & $1^4+4$ & 1 & 2\\
5 & 1 & 0 & 0 & 0 & 0 & $1^5+3$ & 2 & 3\\
6 & 0 & 0 & 0 & 0 & 1 & $1^6+2$ & 2 & 4\\
\bottomrule
\end{tabular}
\end{center}
($1^k$ stands for $k$ singletons) with $a_L = (s + f)/2 - 1$ and $a_R = (s - f)/2 + 1 - h$. Consequently:
\begin{enumerate}[label=(\roman*)]
\item $h \le 1$, $f \le 2$, and $f \le 1$ if $h = 1$.
\item $a_L$ and $a_R$ are integers with $0 \le a_L \le 2$ and $0 \le a_R \le 4$; if $h = 1$, then $a_L \le 1$ and
  $a_R \le 2$.

\item $n_2 + 2 h_4 + h_6 \le (3s + f_3)/2$.
\item The only type with two high fermions is $1+1+3+3$, the only type with a high boson and a
  high fermion is $1+3+4$, and the only type with a six-set boson is $1+1+6$; the high fermions of the
  first two are three-sets.
\end{enumerate}
The rows with $s = 0$ are of the types $2+2+2+2$, $6+2$, $4+2+2$, $4+4$, $3+3+2$ and $5+3$. ($s = 8$ is
excluded because $\theta_0$ does not occur.)
\end{lemma}

\begin{proof}
Since $s \ge 1$, the blocks of size at least $3$ use at most $7$ indices; hence $h \le 1$, $f \le 2$, and $f \le 1$ if $h = 1$, which is (i).
Since $s + f$ is even and $s + 3f \le 8$, one has $2 \le s + f \le 6$ (for $f = 0$ because $s \le 7$), and $s + f \le 4$ if $h = 1$;
moreover $f \le s$, since $f = 2$ forces $s = 2$ and $f = 1$ makes $s$ odd. This gives (ii). By \eqref{eq:kind-count},
\[
  \tfrac12 (3s + f_3) - (n_2 + 2 h_4 + h_6) = 2 (s + f - 2) + \tfrac12 f_5 + 2 h_6 \ge 0,
\]
which is (iii). For the list, there is at most one block of size at least $4$. If it is a six-set, then $s = 2$ and there is nothing
else. If it is a five-set, then $f_3 = h = 0$. If it is a four-set, the remaining $4 - s$ indices hold one three-set ($s = 1$), one
pair ($s = 2$) or nothing ($s = 4$). Otherwise $f_3 \in \{0, 1, 2\}$ with $s$ of the same parity, and $f_3 = 2$ forces $s = 2$. In
each case the remaining indices are pairs, and (iv) is read off the list.
\end{proof}

Accordingly
\begin{equation}\label{eq:core-decomposition}
\begin{aligned}
  P_c &= -T + l^T w + \tfrac12 w^T \Kmat w + \tfrac12 \psi^T G \psi + V,\\
  Q_c &= \phantom{-}T + l'^T w' + \tfrac12 w'^T \Kmat' w' + \tfrac12 \psi'^T G' \psi' + V',
\end{aligned}
\end{equation}
where $V$, $V'$ are the sums of the rows with $s \ge 1$ (the \emph{singleton rows}). The bosonic quadratic form splits
into $2 \times 2$ blocks, one for each complementary pair of four-sets, so its Gaussian integral is explicit.

\begin{lemma}\label{lem:bosonic-data}
For a four-element set $B$ let $\sigma_B = s(\{B, B^c\})$ and for a
six-element set $D$ let $\sigma_D = s(\{D, D^c\})$. The matrix $\Kmat$ has the entries $\Kmat_{B,B^c} =
\Kmat_{B^c,B} = -36\, \sigma_B$, and $\Kmat'$ the entries $\sigma_B$, one $2 \times 2$ block for each of the $35$
complementary pairs, and no others. The linear terms are $l_B = 6\, \sigma_B \pf(Y_{B^c})$, $l'_B = \sigma_B \pf(Y'_{B^c})$,
$l_D = -120\, \sigma_D\, y_{D^c}$ and $l'_D = \sigma_D\, y'_{D^c}$, where $Y_C$ is the principal submatrix on $C$.
With $\Kfull = \diag(t \Kmat, u \Kmat')$ and $\ell_{\mathrm{full}} = (t l, u l')$:
\begin{enumerate}[label=(\alph*)]
\item $\det(I - J \Kfull) = \beta^{70}$, so $\det^{-1/2} = \beta^{-35}$;
\item $\Sigma = (I - J \Kfull)^{-1} J$ has, on a complementary pair of four-sets, the left-left block
  $u \Kmat'/\beta$, the left-right block $I/\beta$ and the right-right block $t \Kmat/\beta$, and on a
  six-set the blocks $0, 1, 0$; all other entries vanish;
\item $\mu = \Sigma \ell_{\mathrm{full}}$ has left part $(z \Kmat' l + u l')/\beta$ and right part $(t l + z \Kmat l')/\beta$ on
  four-sets, and $u l'$, $t l$ on six-sets;
\item on the canonical layer,
  \[
    -tT + uT + \tfrac12 \ell_{\mathrm{full}}^T \Sigma \ell_{\mathrm{full}} = E_0 := -120 z e_1 + \frac{6z}{\beta} e_2 + (u - t) \kappa T.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
All entries are \PI{Lemma~2.8} with the coefficients of the table above. A four-set $B$ gives
$6\, \sigma_B \pf(Y_{B^c})$ in $\Pt$ and $\sigma_B \pf(Y_{B^c})$ in $Q$ (type $4+2+2$), a six-set $D$ gives
$-120\, \sigma_D\, y_{D^c}$ and $\sigma_D\, y_{D^c}$ (type $6+2$), and two complementary four-sets give $-36\, \sigma_B$ and
$\sigma_B$ (type $4+4$). Since $s(B^c, B) = s(B, B^c)$, the matrices are symmetric. Two high bosons in one row must be complementary
four-sets \eqref{eq:kind-count}. (a), (b): on one complementary pair,
$\Kmat' \Kmat = -36 I_2$, so $I - tu \Kmat' \Kmat = \beta I_2$, and $(I - J \Kfull)^{-1} =
\beta^{-1} \begin{psmallmatrix} I & u \Kmat'\\ t \Kmat & I \end{psmallmatrix}$. (c) is $\Sigma \ell_{\mathrm{full}}$. (d) Six-sets contribute
$(t l_D)(u l'_D) = -120 z\, y_E y'_E$ with $E = D^c$; on the canonical layer this is $-120 z \lambda_i$ if $E$
is the canonical pair $i$ and $0$ otherwise, in total $-120 z e_1$. On the canonical layer $\pf(Y_B) = r_k r_l$ if $B$ is the union of
the canonical pairs $k$, $l$, and $0$ otherwise. So only the three complementary pairs $\{B, B^c\}$ of such unions contribute, with
$\sigma_B = 1$, since the word $B, B^c$ permutes whole canonical pairs. By (b), the pair with $B$ the union of the canonical pairs
$k$, $l$ and $B^c$ that of $i$, $j$ contributes $(6z/\beta)(\lambda_i \lambda_j + \lambda_k \lambda_l)$ through the left-right block of $\Sigma$
and $(36z/\beta)(t - u)\, T$ through the left-left and right-right blocks, that is
\[
  \frac{6z}{\beta} (\lambda_i \lambda_j + \lambda_k \lambda_l) + \frac{36 z}{\beta} (t - u)\, T.
\]
The sum over the three pairs is $(6z/\beta)\, e_2 + 108 z (t - u) T/\beta$, and adding $-tT + uT$ gives
$(u - t) T (1 - 108 z/\beta) = (u - t) \kappa T$.
\end{proof}

On the canonical layer the fermionic quadratic form of \eqref{eq:core-decomposition} also splits into small blocks, and
Lemma~\ref{lem:grassmann-gaussian} turns its pairing into a product of determinants.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize, x=0.85cm, y=1cm]
  \begin{scope}
    \node at (-1.1, 0) {(a)};
    \foreach \q/\a/\b in {1/0/1, 2/2/3, 3/4/5, 4/6/7}
      {\draw[black!25, line width=9pt, line cap=round] (\a,0) -- (\b,0);
       \node[black!55] at ({(\a+\b)/2},-0.5) {$r_{\q}$};}
    \draw[line width=2.2pt] (6,0) -- (7,0);
    \foreach \i in {0,2,4} {\fill (\i,0) circle (3.2pt);}
    \foreach \i in {1,3,5} {\filldraw[fill=white, thick] (\i,0) circle (3.2pt);}
    \foreach \i in {0,...,7} {\node at (\i,0.42) {$\i$};}
    \node[anchor=west] at (8.1,0) {$I = \{0,2,4\}$, $J = \{1,3,5\}$:\quad
      $\begin{pmatrix} 0 & r_4\\ -r_4 & 0 \end{pmatrix}$};
  \end{scope}
  \begin{scope}[yshift=-1.9cm]
    \node at (-1.1, 0) {(b)};
    \foreach \q/\a/\b in {1/0/1, 2/2/3, 3/4/5, 4/6/7}
      {\draw[black!25, line width=9pt, line cap=round] (\a,0) -- (\b,0);
       \node[black!55] at ({(\a+\b)/2},-0.5) {$r_{\q}$};}
    \draw[line width=2.2pt] (6,0) -- (7,0);
    \foreach \i in {0,2,3} {\fill (\i,0) circle (3.2pt);}
    \foreach \i in {1,4,5} {\filldraw[fill=white, thick] (\i,0) circle (3.2pt);}
    \foreach \i in {0,...,7} {\node at (\i,0.42) {$\i$};}
    \node[anchor=west] at (8.1,0) {$I = \{0,2,3\}$, $J = \{1,4,5\}$:\quad
      $C_1 = \begin{pmatrix} 0 & r_4 & r_3\\ r_4 & 0 & r_2\\ r_3 & r_2 & 0 \end{pmatrix}$};
  \end{scope}
\end{tikzpicture}

\caption{The three-sets in the proof of Lemma~\ref{lem:fermionic-base}: black dots form $I$, white dots $J$, and the black bar is the pair
$E = I^c \setminus J$ (signs omitted). (a) A three-set meeting three canonical pairs once each; these sets give $16$ blocks of size $2$,
contributing the $d_i$. (b) A three-set made of a canonical pair and one element of the pair $j$; for each $j$ these sets give one block
with the matrix $C_j$, contributing $g_j$.}
\label{fig:three-sets}
\end{figure}

\begin{lemma}\label{lem:fermionic-base}
Index the left high fermions by the $56$ three-sets $I$ (variable
$\xi_I$) and the $56$ five-sets, the latter labelled by their complementary three-set $I$ (variable
$\eta_I$, oriented so that the $5+3$ term of $Q$ is $+\xi_I \eta_I$). For disjoint three-sets $I$, $J$ with
$E = I^c \setminus J$ put $\Omega_{I,J}(Y) = s(I, J, E)\, y_E$ (the sign of the word $I, J, E$), and
$\Omega_{I,J} = 0$ for overlapping $I$, $J$. Then
$G = \begin{psmallmatrix} 4 \Omega(Y) & -48 I\\ 48 I & 0 \end{psmallmatrix}$ and
$G' = \begin{psmallmatrix} \Omega(Y') & I\\ -I & 0 \end{psmallmatrix}$, and on the canonical layer
\[
\begin{split}
  F := \langle E(tG), E(uG') \rangle &= \sum_K (4z)^{|K|/2} h^{56-|K|} \pf(\Omega_K)^2 = \det(h I + 2 \sqrt z\, \Omega)\\
  &= \prod_{i=1}^4 d_i^4 \prod_{j=1}^4 g_j,
\end{split}
\]
\[
  d_i = h^2 + 4 z \lambda_i, \qquad g_j = h^6 + 8 z S_j h^4 + 16 z^2 S_j^2 h^2 + 256 z^3 P_j,
\]
with $S_j = \sum_{i \ne j} \lambda_i$, $P_j = \prod_{i \ne j} \lambda_i$. In particular $F$ is a polynomial in
$z$ and $\lambda$ with $F(0, \lambda) = 1$.
\end{lemma}

\begin{proof}
The coefficients are \PI{Lemma~2.8} with the table above. Two three-sets $I$, $J$ and the pair $E = I^c \setminus J$ give
$4\, s(I, J, E)\, y_E$ in $\Pt$ and $s(I, J, E)\, y_E$ in $Q$ (type $3+3+2$), and a five-set and its complementary
three-set give $-48$ and $1$ (type $5+3$), up to the orientation of $\eta_I$ fixed above. In
$\langle E(tG), E(uG') \rangle = \sum_J \pf(tG_J) \pf(uG'_J)$, an index $\eta_I$ in $J$ must be matched with $\xi_I$, and the
remaining $\xi$-indices $K$ by $\Omega$; the signs agree on both sides. Summing over the choice of the
pairs $(\xi_I, \eta_I)$ for the $56 - |K|$ indices outside $K$ gives the factor $(1 - 48z)^{56-|K|} = h^{56-|K|}$.
The identity $\sum_K x^{|K|} \pf(\Omega_K)^2 = \det(I + x \Omega)$ (principal minors of an antisymmetric
matrix are squares of Pfaffians \cite[Lemma~A.2(b)]{CSS}) gives the determinant. On the canonical layer $\Omega$ splits into
blocks (Figure~\ref{fig:three-sets}): the $32$ three-sets meeting three different canonical pairs in one element each pair up
into $16$ blocks $\begin{psmallmatrix} 0 & \pm r_i\\ \mp r_i & 0 \end{psmallmatrix}$, four for each $i$ ($i$ the untouched pair); each contributes
$\det\bigl(h I_2 + 2 \sqrt z \begin{psmallmatrix} 0 & r\\ -r & 0 \end{psmallmatrix}\bigr) = h^2 + 4z r^2 = d_i$. The $24$ three-sets consisting of a
whole canonical pair and one element of another pair form, for each $j$, one $6 \times 6$ block
$\begin{psmallmatrix} 0 & C_j\\ -C_j & 0 \end{psmallmatrix}$, where $C_j$ is the symmetric $3 \times 3$ matrix with zero diagonal and the three radii
$r_i$, $i \ne j$, off the diagonal (after orienting the basis); its contribution is
$\det(h^2 I_3 + 4z C_j^2) = h^6 + 4z h^4 \tr(C_j^2) + 16 z^2 h^2 e_2(C_j^2) + 64 z^3 \det(C_j)^2$ with
$\tr(C_j^2) = 2 S_j$, $e_2(C_j^2) = S_j^2$ (the eigenvalues of $C_j$ sum to $0$) and $\det C_j = 2 \prod_{i \ne j} r_i$.
\end{proof}

\subsection{The exact-mask kernels}\label{subsec:exact-mask-kernels}

The singleton rows are nilpotent, so their exponential is a finite product, and each of its terms is evaluated by the
three Gaussian lemmas. After normalisation by explicit powers of $\beta$ and by $e^{E_0}$, the exact-mask kernels are
polynomials.

\begin{proposition}\label{prop:exact-mask-kernels}
For $M \subseteq \{1, \dots, 7\}$ put
\[
  \Pi_M = \beta^{35 + 2|M|} e^{-E_0}\, C_M(t, u; \Lambda(\mathbf r), \Lambda(\mathbf r)).
\]
Then:
\begin{enumerate}[label=(\alph*)]
\item $\Pi_M \in \Z[t, u, r_1, \dots, r_4]$, $\Pi_\emptyset = F$, and every monomial $t^a u^b r^\gamma$ of $\Pi_M$ satisfies
  $\gamma_i \ge |a - b|$ and $\gamma_i \equiv a + b \pmod 2$ for $i = 1, \dots, 4$, that is, $\Pi_M$ is charge balanced.
\item $\deg_t \Pi_M \le 56 + 3|M|$ and $\deg_u \Pi_M \le 56 + 3|M|$.
\item Every monomial $t^a u^b$ of $\Pi_M$ satisfies $|a - b| \le |M|$.
\item $\Pi_M(t, u) = \Pi_M(-u, -t)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Every singleton row $v_\rho$ is even and contains a singleton, so $v_\rho^2 = 0$, and the rows commute.
Hence $\exp(tV) = \prod_\rho (1 + t v_\rho)$, and by \eqref{eq:core-decomposition}
\[
  e^{t P_c} = e^{-tT} e^{t(l^T w + \frac12 w^T \Kmat w)} E(tG) \prod_\rho (1 + t v_\rho),
\]
and likewise on the right. For exact mask $M$ only products of rows with pairwise disjoint singleton sets
whose union is $M$ contribute: a set $R$ of left rows with $j = |R| \le |M|$ and a set $R'$ of right rows with
$k = |R'| \le |M|$. Bring each such product into the form $c\, b(w)\, \theta_M \psi_K$ with the singletons in
front ($c \in \Z[r]$ up to sign, $b$ a monomial in high bosons of degree at most $j$, since each row has
$h \le 1$ by Lemma~\ref{lem:singleton-rows}(i)). The pairing of such products factorises into the bosonic pairing and the Grassmann
pairing, and $\langle \theta_M \psi_K X, \theta'_M \psi'_L X' \rangle = \langle \psi_K X, \psi'_L X' \rangle$ for the normal order with
singletons first. Lemmas~\ref{lem:bosonic-gaussian}, \ref{lem:bosonic-data} and~\ref{lem:grassmann-gaussian} give the finite expansion
\begin{equation}\label{eq:finite-expansion}
  \Pi_M = \beta^{2|M|} \sum_{R, R'} t^{|R|} u^{|R'|}\, c\, c'\, E[b(w)\, b'(w')]\;
  \epsilon_{K,L} \pf\bigl( \Mcal(t,u) \setminus (K, 112 + L) \bigr),
\end{equation}
with $\Mcal(t, u) = \begin{psmallmatrix} tG & I\\ -I & -uG' \end{psmallmatrix}$ and $\Mcal \setminus (K, 112 + L)$ the matrix with these
rows and columns removed; the factors $e^{-tT + uT + \frac12 \ell_{\mathrm{full}}^T \Sigma \ell_{\mathrm{full}}} = e^{E_0}$ and $\beta^{-35}$ have been cancelled.

(a) Each Wick factor of $E[b b']$ is an entry of $\Sigma$ or $\mu$, a polynomial in $t$, $u$, $r$ with integer
coefficients divided by $\beta^0$ or $\beta^1$, Wick's rule has integer weights, and there are at most
$j + k \le 2|M|$ factors, so $\beta^{2|M|} E[b b'] \in \Z[t, u, r]$. The Pfaffian minors and the row coefficients
are integer polynomials. The degree condition holds for $C_M(\Lambda(\mathbf r), \Lambda(\mathbf r))$ by \PI{Lemma~3.4}. It also holds for $\beta$ and
$e^{-E_0}$, since the monomials of $z e_1$, $z e_2/\beta$ and $\beta$ have $a = b$ and those of $(u - t)\kappa T$ have $|a - b| = 1$ and
$\gamma_i = 1$. It is preserved under products, since $|a - b| + |a' - b'| \ge |a + a' - b - b'|$. For $M$ empty, \eqref{eq:finite-expansion} has the single term $F$.

(b) In a term of \eqref{eq:finite-expansion} let $f_L$ be the number of left high fermions in the rows $R$ and $b_6$
the number of right six-set means in the Wick term. The Pfaffian minor is a sum over perfect matchings
of the remaining indices, and each edge inside the left block carries $t$; the $112 - f_L$ remaining left
indices allow at most $56 - f_L/2$ such edges. By Lemma~\ref{lem:bosonic-data}(b), (c) a Wick factor on four-sets is a
numerator of $t$-degree at most $1$ over $\beta$, and a factor on six-sets has no denominator and $t$-degree
$1$ only for a right mean $t\, l_D$; so $\beta^{2|M|} E[bb']$ has $t$-degree at most $2|M| + b_6$. A right row
with a six-set boson is of type $1+1+6$ (Lemma~\ref{lem:singleton-rows}(iv)), so $b_6 \le |M|/2$. Finally $t^j$ with
$j - f_L/2 = \sum_{\rho \in R} (1 - f_\rho/2) = |M|/2 - \sum_{\rho \in R} a_L(\rho) \le |M|/2$, since the rows of $R$ use the $|M|$
singletons and $a_L \ge 0$ (Lemma~\ref{lem:singleton-rows}(ii)). Altogether
$\deg_t \le (56 - f_L/2) + 2|M| + |M|/2 + j \le 56 + 3|M|$. The bound for $u$ follows from (d).

(c) Give $t$ the weight $+1$, $u$ the weight $-1$ and $z$ weight $0$, and let $\delta$ be the weight of a term of
\eqref{eq:finite-expansion}. Rows contribute $j - k$. By Lemma~\ref{lem:bosonic-data}(b), (c), the mean of a left boson has weight $0$ or $-1$,
the mean of a right boson weight $+1$ or $0$, and a covariance has weight $-1$ (left-left), $0$
(left-right) or $+1$ (right-right); so the bosonic weight is at most the number $h_R$ of right bosons used.
In a perfect matching of the remaining fermion indices, left-left edges have weight $+1$, right-right
edges $-1$ and the identity edges $0$; if $f_L$, $f_R$ are the numbers of left and right high fermions used by
the rows, the fermionic weight is $(f_R - f_L)/2$. Since $1 - f/2 = s/2 - a_L$ and $-1 + h + f/2 = s/2 - a_R$, and each side uses $|M|$ singletons,
\[
  \delta \le \sum_{\rho \in R} (1 - f_\rho/2) + \sum_{\rho \in R'} (-1 + h_\rho + f_\rho/2) = |M| - \sum_{\rho \in R} a_L(\rho) - \sum_{\rho \in R'} a_R(\rho) \le |M|
\]
by Lemma~\ref{lem:singleton-rows}(ii). The lower bound $-|M|$ follows from (d).

(d) Let $D$ be the diagonal substitution $z_B \mapsto m_{|B|} z_B$; on pair variables it is multiplication by $m_2 = -1$. By
\PI{(2.1)}, $\Pt(w, Y) = -Q(Dw, -Y)$, where $w$ stands for the non-pair variables. $P_c$ and $Q_c$ arise from $\Pt$ and $Q$ by setting
the same variables to zero ($\theta_0$, $y_I$ and the seven-block variables), which commutes with $D$, so $P_c(w, Y) = -Q_c(Dw, -Y)$.
Since $D$ is diagonal, $\langle f \circ D, h \rangle = \langle f, h \circ D \rangle$, the pairing is symmetric, and $D$ preserves every singleton mask.
Moving $D$ to the right side and exchanging the two arguments gives $C_M(t, u; Y, Y') = C_M(-u, -t; -Y', -Y)$. On the canonical
layer the right side is at $(-u, -t; -\Lambda(\mathbf r), -\Lambda(\mathbf r))$, and
$-\Lambda(\mathbf r) = \Lambda(-\mathbf r)$. Changing the sign of all four radii multiplies a monomial $t^a u^b r^\gamma$ by
$(-1)^{|\gamma|} = 1$, since all $\gamma_i$ have the same parity by (a). Finally
$E_0(t, u) = E_0(-u, -t)$ and $\beta$, $z$ are invariant under $(t, u) \mapsto (-u, -t)$.
\end{proof}

\subsection{The prefactor}\label{subsec:prefactor-definition}

Summing the exact-mask kernels with the weights of Lemma~\ref{lem:whole-seven-blocks} gives the polynomial of
\eqref{eq:source-prefactor}.

\begin{definition}\label{def:prefactor}
$P^* = \sum_{M \subseteq \{1,\dots,7\}} \omega^{7-|M|} \beta^{14-2|M|}\, \Pi_M$.
\end{definition}

\begin{proposition}\label{prop:prefactor}
\begin{enumerate}[label=(\alph*)]
\item $K^{(0)}(t, u; \Lambda(\mathbf r), \Lambda(\mathbf r)) = e^{5040 tu + E_0} \beta^{-49} P^*$.
\item $P^* \in \Z[t, u, r_1, \dots, r_4]$, and every monomial $t^a u^b r^\gamma$ of $P^*$ satisfies $\gamma_i \ge |a - b|$ and
  $\gamma_i \equiv a + b \pmod 2$, that is, $P^*$ is charge balanced. Moreover $\deg_t P^*, \deg_u P^* \le 77$, $P^*$ has
  shift band $7$, and $P^*(t, u) = P^*(-u, -t)$.
\item Write $P^*(t, z/t) = \sum_d C_d(z, r)\, t^d$. Then $C_d = 0$ for $|d| > 7$, $C_{-d} = (-z)^d C_d$, and for
  $0 \le d \le 7$
  \[
    C_d = T^d\, \widehat R_d(z, \lambda), \qquad \widehat R_d \in \Z[z, \lambda], \qquad \deg_z \widehat R_d \le 77 - d.
  \]
  Consequently
  \begin{equation}\label{eq:shift-expansion}
    P^* = \widehat R_0(tu, \lambda) + \sum_{d=1}^7 \bigl(t^d + (-1)^d u^d\bigr)\, T^d\, \widehat R_d(tu, \lambda).
  \end{equation}
\item Each $\widehat R_d$ is symmetric in $\lambda_2, \lambda_3, \lambda_4$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is Lemma~\ref{lem:whole-seven-blocks} with the definition of $\Pi_M$. (b) follows from Proposition~\ref{prop:exact-mask-kernels}, since $\omega$ and
$\beta$ are integer polynomials in $z$ without radii. The $t$-degree is at most
$(7 - |M|) + (14 - 2|M|) + (56 + 3|M|) = 77$. The band follows from Proposition~\ref{prop:exact-mask-kernels}(c), since $\omega$ and $\beta$
have weight $0$, and the exchange symmetry from Proposition~\ref{prop:exact-mask-kernels}(d). (c) Substituting $u = z/t$,
the monomial $t^a u^b$ becomes $t^{a-b} z^b$, so $C_d = \sum_b c_{d+b, b}\, z^b$, where $c_{a,b}$ is the
coefficient of $t^a u^b$; since $d + b \le 77$ this gives the band and the degree bound. The exchange symmetry gives
$P^*(t, z/t) = P^*(-z/t, -t)$, whose $t^{-d}$ coefficient is $(-z)^d C_d$. For $d \ge 0$ every monomial of $C_d$ comes
from a monomial $t^a u^b$ with $a - b = d$, so by (b) all exponents $\gamma_i$ are $\ge d$ and $\equiv d \pmod 2$; hence $C_d/T^d$
is a polynomial in $z$ and $\lambda$. \eqref{eq:shift-expansion} is the resummation of these facts.
(d) Let $g$ be the permutation matrix of a permutation of $\{2, \dots, 7\}$ that permutes the canonical
pairs $2, 3, 4$ as wholes and keeps the order inside each pair. It fixes $0$ and $1$, is even, and
$g^T \Lambda(\mathbf r) g = \Lambda(\mathbf r')$ with $r'$ a permutation of $(r_2, r_3, r_4)$. As in the proof of
\PI{Proposition~4.4}, $K^{(0)}(\Lambda(\mathbf r'), \Lambda(\mathbf r')) = K^{(0)}(\Lambda(\mathbf r), \Lambda(\mathbf r))$, and $E_0$, $\beta$ are
symmetric.
\end{proof}

\subsection{The moment identity}\label{subsec:moment-identity}

Put $x = z \kappa^2 e_4$ and $\mathcal B_d(x) = \sum_{j \ge 0} (-x)^j/(j!\,(j+d)!)$ for $d \ge 0$. For a monomial
$\mu = t^a u^b T^d \lambda^\alpha$ with $d = |a - b|$ and $M = \max(a, b)$ put
\begin{equation}\label{eq:diag}
  \mathrm{Diag}(\mu) = (-1)^{\max(b-a, 0)}\, z^M \kappa^d e_4^d \lambda^\alpha\, \mathcal B_d(x),
\end{equation}
extended linearly to charge-balanced polynomials. For a charge-balanced $P$ put
\begin{equation}\label{eq:moment-functional}
  H_P(z) = \beta^{-49}\, \mathcal M_4\bigl[ e^{-120 z e_1 + 6 z e_2/\beta}\, \mathrm{Diag}(P) \bigr],
\end{equation}
with $\mathcal M_4 = Z_4 R_4$ applied coefficientwise. Lemma~\ref{lem:moment-sum} gives the coefficients of $H_\mu$ for a monomial
$\mu$ explicitly; $H_\mu$ starts with $z^M$. The proof below shows that $\mathrm{Diag}(\mu)$ is the part of
$\mu\, e^{(u-t)\kappa T}$ that depends on $t$ and $u$ only through $z$.

\begin{theorem}\label{thm:moment-identity}
As formal power series in $z$:
\begin{enumerate}[label=(\alph*)]
\item \begin{gather*}
  Z_4 \sum_{N \ge 0} A(N) \frac{z^N}{N!} = e^{5040z}\, H_{P^*}(z),\\
  \mathrm{Diag}(P^*) = \widehat R_0\, \mathcal B_0(x) + 2 \sum_{d=1}^7 (z \kappa e_4)^d\, \widehat R_d\, \mathcal B_d(x);
  \end{gather*}
\item $H_{P^*} = Z_4\, \Phi_7$ with the series $\Phi_7$ of \PI{Lemma~2.5}.
\end{enumerate}
\end{theorem}

\begin{proof}
By \PI{Proposition~4.4} and Proposition~\ref{prop:prefactor}(a),
\[
  \frac{A(N)}{N!} = R_4\bigl( [t^N u^N]\, e^{5040 tu + E_0} \beta^{-49} P^* \bigr)
\]
with $E_0$ from Lemma~\ref{lem:bosonic-data}(d). As in the proof of \PI{Lemma~6.2}, with
$\sigma_4 = -1$ and $T$ replaced by $\kappa T$, only the diagonal part of $P^* e^{(u-t) \kappa T}$ matters, and for a monomial
$t^a u^b$ with $d = |a - b|$ it is
\begin{equation}\label{eq:diagonal-part}
  (-1)^{\max(b-a, 0)} z^{\max(a,b)} (\kappa T)^d \mathcal B_d(x).
\end{equation}
For $\mu = t^a u^b T^d \lambda^\alpha$ one has $T^d \cdot T^d = e_4^d$, so the diagonal part of $\mu\, e^{(u-t)\kappa T}$ is
$\mathrm{Diag}(\mu)$. This gives the first identity of (a), and (b) follows from it and \PI{Lemma~2.5}. For the second identity of (a) use \eqref{eq:shift-expansion}: $t^d T^d \widehat R_d(tu, \lambda)$ and $(-1)^d u^d T^d \widehat R_d(tu, \lambda)$ have the
same diagonal part $z^d \kappa^d e_4^d \widehat R_d \mathcal B_d(x)$, because the sign $(-1)^d$ cancels the sign in \eqref{eq:diagonal-part}.
\end{proof}

\subsection{The criterion for \texorpdfstring{$p + 7$}{p + 7}}\label{subsec:criterion-seven}

The coefficients of $H_\mu$ are finite sums. For integers $k_1, k_2, k_3, q \ge 0$ put
\[
  G_q(k_1, k_2, k_3) = [z^q]\, (1 - 72z)^{k_1} (1 + 36z)^{-k_2} (1 + 120z)^{-k_3},
\]
and $\mathcal M(\alpha, k, l) = \mathcal M_4(\lambda^\alpha e_4^k e_2^l)$ for $\alpha \in \N^4$ and $k, l \ge 0$.

\begin{lemma}\label{lem:moment-sum}
Let $\mu = t^a u^b T^d \lambda^\alpha$ be a charge-balanced monomial, with $d = |a - b|$, $\alpha \in \N^4$ and $M = \max(a, b)$.
\begin{enumerate}[label=(\alph*)]
\item $G_q$ is an integer, and
\begin{multline}\label{eq:moment-sum}
    H_\mu(z) = \sum_{j, l, q \ge 0} (-1)^{j + \max(b-a, 0)}\, 6^l\, \frac{\mathcal M(\alpha, d+j, l)}{j!\,(j+d)!\,l!}\\
  \cdot G_q\bigl(d + 2j,\ 49 + d + 2j + l,\ 28 + |\alpha| + 4(d+j) + 2l\bigr)\, z^{M+j+l+q}.
\end{multline}
\item $H_\mu$ has integer coefficients.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The series $(1 + cz)^{-k}$ have integer coefficients. For the formula insert \eqref{eq:diag} into \eqref{eq:moment-functional} and
expand $\mathcal B_d(x)$ (index $j$) and $e^{6 z e_2/\beta} = \sum_l 6^l z^l e_2^l/(l!\, \beta^l)$ (index $l$); use
$\kappa^{d+2j} = (1 - 72z)^{d+2j} \beta^{-d-2j}$ and \PI{Lemma~4.2} for $e^{-120 z e_1}$ and the homogeneous polynomial
$\lambda^\alpha e_4^{d+j} e_2^l$ of degree $|\alpha| + 4(d+j) + 2l$.

(b) The proof of \PI{Lemma~6.1}, with $g = e_2$, shows that $j!\,(j+d)!\,l!$ divides $\mathcal M(\alpha, d+j, l)$. The factors $6^l$ and $G_q$ are integers.
\end{proof}

By Theorem~\ref{thm:moment-identity}(b), $H_{P^*} = Z_4\, \Phi_7$, so the criterion \PI{Theorem~2.6} can be evaluated on $P^*$. The functional below is that of \PI{Theorem~6.3}, applied to $H_P$
instead of the moment series of the source $C_7$.

\begin{theorem}\label{thm:uniform-precise}
Let $p > 7$ be prime, and for a charge-balanced polynomial $P$ with coefficients in $\Z_{(p)}$ put
\begin{equation}\label{eq:w-functional}
  W_p(P) = \sum_{j=0}^{p-1} (-1)^j\, j!\, 5040^{\,p-1-j}\, [z^{8+j}]\, H_P - \frac{5040^7}{7}\, [z^0]\, H_P.
\end{equation}
Then $W_p(P) \in \Z_{(p)}$ depends modulo $p$ only on $P$ modulo $p$, and with $A = A(p + 7)$
\[
  \frac{D_{p+7}}{p^3} \equiv \frac{720^2}{Z_4}\, W_p(P^*), \qquad \frac{A}{p} \equiv \frac{7 \cdot 720}{Z_4}\, W_p(P^*) \pmod p.
\]
\end{theorem}

\begin{proof}
The weights are integers, and by Lemma~\ref{lem:moment-sum}(b) the coefficients of $H_P$ lie in $\Z_{(p)}$ and depend linearly on $P$; this
gives the first claim. By Proposition~\ref{prop:prefactor}(b) and Theorem~\ref{thm:moment-identity}(b), $P^*$ is charge balanced and
$H_{P^*} = Z_4 \Phi_7$; in particular $[z^0] H_{P^*} = Z_4$, a unit modulo $p$ \PI{Lemma~4.3}. With $5040^{p-1-j} \equiv 5040^{-j} \pmod p$,
\PI{Theorem~2.6} for $m = 7$ gives the first congruence, and \PI{Proposition~2.1}, $D_{p+7}/p^3 \equiv (720/7)\, A/p$, the second.
\end{proof}

\section{Proof of Theorem~\ref{thm:order-120}}\label{sec:proof-main}

Appendix~\ref{sec:computing} evaluates $W_p(P^*)$ for the ten primes. $P^*$ is evaluated modulo $p$ at $1\,077\,440$ points by the
point formula of Theorem~\ref{thm:point-formula}; the radial symmetrisations of its shift coefficients are reconstructed by
interpolation under the degree bounds of Proposition~\ref{prop:degree-bounds} (Lemma~\ref{lem:lower-set-interpolation}) and contracted
with the radial moments of Section~\ref{sec:radial-moments}. All controls of Section~\ref{subsec:controls} passed, and the sector values
are listed in Section~\ref{subsec:family-run}. The result is:
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{l*{10}{r}}
\toprule
$p$ & $113$ & $139$ & $181$ & $199$ & $211$ & $241$ & $283$ & $293$ & $317$ & $337$\\
$W_p(P^*) \bmod p$ & $101$ & $44$ & $74$ & $76$ & $107$ & $176$ & $108$ & $228$ & $145$ & $18$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:order-120}]
By Theorem~\ref{thm:uniform-precise}, $D_n/p^3 \equiv 720^2\, W_p(P^*)/Z_4 \pmod p$, which gives the residues of
Theorem~\ref{thm:order-120}; they are nonzero, so $v_p(D_n) = 3$. For example, for $p = 113$: $Z_4 \equiv 55$ and $720^2 \equiv 69$, so
$720^2/Z_4 \equiv 67$ and $D_{120}/113^3 \equiv 67 \cdot 101 \equiv 100$.
\end{proof}

\section{Concluding remarks}\label{sec:open-points}

Several questions remain.
\begin{enumerate}[label=(\arabic*)]
\item \emph{An independent evaluation.} Unlike the orders $94$ and $118$ in \cite{AT26}, the ten orders rest on one evaluation
  of Theorem~\ref{thm:point-formula}, checked as in Section~\ref{subsec:controls}. A second evaluation built differently would give
  the same kind of certificate.
\item \emph{Larger offsets.} The eight even orders below $400$ not covered here need an offset $m \ge 9$. For ten indices
  the singleton-free row type $4 + 3 + 3$ is cubic in the high variables, so the elimination of Section~\ref{sec:prefactor} is no
  longer Gaussian \PI{Section~8}.
\item \emph{Further primes.} For $p > 337$ the criterion can be evaluated in the same way. For a prime with $W_p(P^*) \equiv 0$
  the criterion is inconclusive; a further $p$-adic digit, which would also need a refinement of the ladder congruence of
  \cite[Corollary~7.3]{AT26}, or a different prime may still decide the order.
\end{enumerate}

\paragraph{Formalisation.}
The following are formalised in Lean~4 \cite{Lean4} (version 4.34.0) with Mathlib \cite{mathlib} (release v4.34.0) and
checked by the kernel: Lemma~\ref{lem:singleton-rows}; Lemma~\ref{lem:moment-sum}, with $H_P$ defined by
\eqref{eq:moment-functional}; Theorem~\ref{thm:uniform-precise}, with the identity $H_{P^*} = Z_4 \Phi_7$ of
Theorem~\ref{thm:moment-identity}(b) as a hypothesis; Lemma~\ref{lem:weights-mod-p3}(a) and~(b); the identity
\eqref{eq:gradient-identity}; the statement of Lemma~\ref{lem:lower-set-interpolation} that the values at the points
$x_\alpha$ determine $f$; and the statements of \cite{PartI} used here that are formalised there. From the identity
$H_{P^*} = Z_4 \Phi_7$ and the ten values of $W_p(P^*)$ modulo $p$ in Section~\ref{sec:proof-main}, the formalisation derives
Theorem~\ref{thm:order-120}, and it checks the arithmetic of the tables in Sections~\ref{sec:proof-main}
and~\ref{subsec:family-run}. Not formalised are the elimination of Section~\ref{sec:prefactor}, which gives $P^*$ and
Theorem~\ref{thm:moment-identity}, the point formula and the degree bounds of Appendix~\ref{sec:computing}, the recursion of
Proposition~\ref{prop:moment-recursion}, and the computation. The sources are in the directory \texttt{lean} of the
repository (Section~\ref{subsec:code-data}), and \texttt{lake build} checks these proofs.

\section*{Use of AI}
AI tools (Claude by Anthropic and Codex by OpenAI) were used in the course of this research to explore mathematical
ideas, develop and check proofs, implement and test computations, and prepare the manuscript. The author critically
reviewed the mathematical arguments and references, cross-checked the computer-assisted results as described in
Section~\ref{sec:computation}, and takes full responsibility for the content.

\appendix
\section{Computing \texorpdfstring{$W_p(P^*)$}{Wp(P*)}}\label{sec:computing}

Theorem~\ref{thm:uniform-precise} reduces the order $p + 7$ to the single number $W_p(P^*)$. To compute it, $P^*$ is evaluated modulo $p$ at many points by a closed point formula (Section~\ref{sec:point-evaluation});
its radial symmetrisation is reconstructed by interpolation under the degree bounds of Section~\ref{sec:degree-bounds} and contracted with the radial
moments of Section~\ref{sec:radial-moments}.

\subsection{Evaluating \texorpdfstring{$P^*$}{P*} at a point}\label{sec:point-evaluation}

The finite expansion \eqref{eq:finite-expansion} proves that $P^*$ is a polynomial with the bounds of Section~\ref{sec:degree-bounds}; the
point formula below evaluates the same polynomial efficiently, but by itself it would not prove polynomiality, since it inverts a
matrix. $P^*$ has far too many coefficients to be expanded symbolically from \eqref{eq:finite-expansion}, but its eight
shift coefficients $C_0, \dots, C_7$ of Proposition~\ref{prop:prefactor}(c) can be evaluated at any given point
$(z, r_1, \dots, r_4)$ of $\F_p^5$ at which $\beta$ and $F$ do not vanish. The high bosons are integrated first, while the singleton rows are still
present, and then the high fermions. What remains is an ``effective action'' in the $14$ singleton
variables, from which all $2^7$ exact masks are read off at once.

\subsubsection{Normalised variables}\label{subsec:normalised-variables}

The Gaussian identities are first derived as formal identities in characteristic $0$; the normalised contractions are then
evaluated over $\Q(z, r)$. Every quantity in the final formula
\eqref{eq:point-formula} lies in $\Z[1/210][z, r, \beta^{-1}, F^{-1}]$, since $\exp(\Ecal)$ stops after the seventh power, so the formula
can be reduced modulo every prime $p > 7$ at points with $\beta(z) \ne 0$ and $F(z, r) \ne 0$.
Write $\varepsilon$ for a formal variable standing for $1/t$, so $u = z \varepsilon$. Replace every left singleton and
left high fermion by $\varepsilon^{1/2}$ times a new variable, every right singleton by $\varepsilon^{1/2}$ times, and
every right high fermion by $\varepsilon^{-1/2}$ times a new variable, and every right high boson $w'_B$ by
$w'_B / \varepsilon$ (formally adjoin $\varepsilon^{1/2}$; it disappears from all final expressions).

\begin{lemma}\label{lem:normalised-variables}
After this substitution:
\begin{enumerate}[label=(\roman*)]
\item A left singleton row with $s$ singletons, $f$ high fermions and $h$ high bosons, coefficient $c$,
  becomes $c\, \varepsilon^{(s+f)/2 - 1}$ times the new monomial; a right one, with the sign $(-1)^{(s+f)/2}$ of $\rho$
  (Lemma~\ref{lem:berezin}) included, becomes $(-1)^{(s+f)/2} z c\, \varepsilon^{(s-f)/2 + 1 - h}$ times the new monomial. All these
  exponents are nonnegative integers, by Lemma~\ref{lem:singleton-rows}(ii).
\item The base fermion matrix becomes $\Mcal_0 = \begin{psmallmatrix} G & I\\ -I & -z G' \end{psmallmatrix}$ (independent of $\varepsilon$), and
  $\pf(\Mcal_0) = F$.
\item For the singleton-free bosonic Gaussian of Lemma~\ref{lem:bosonic-data}, the vector $(w, w'/t)$ has mean
  $\nu + \varepsilon \eta$ and covariance $\varepsilon \Sigma_0$, where on a complementary pair of four-sets
  \[
    \nu = (z \Kmat' l/\beta,\ l/\beta), \qquad \eta = (z l'/\beta,\ z \Kmat l'/\beta), \qquad
    \Sigma_0 = \begin{pmatrix} z \Kmat'/\beta & I/\beta\\ I/\beta & \Kmat/\beta \end{pmatrix},
  \]
  and on a six-set $\nu = (0, l)$, $\eta = (z l', 0)$, $\Sigma_0 = \begin{psmallmatrix} 0 & 1\\ 1 & 0 \end{psmallmatrix}$.
\item For an exact mask $M$ the coefficient of $\theta_M \theta'_M$ in the original variables is $t^{|M|}$
  times the coefficient of the new variables.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Left: $t \cdot \varepsilon^{s/2} \varepsilon^{f/2} = \varepsilon^{(s+f)/2 - 1}$. Right: $u (\varepsilon^{1/2})^s (\varepsilon^{-1/2})^f
(1/\varepsilon)^h = z\, \varepsilon^{1 + (s-f)/2 - h}$. These are the orders $a_L$ and $a_R$ of Lemma~\ref{lem:singleton-rows}. (ii) The left quadratic
part $t \frac12 \psi^T G \psi$ becomes $\frac12 \psi^T G \psi$. The right one, with the sign $-1$ of $\rho$ on quadratic
terms, becomes $-z \frac12 \psi'^T G' \psi'$. The identity coupling of Lemma~\ref{lem:berezin} and the coefficient extraction of
the $224$ high fermions are unchanged, since the scalings of the two sides cancel (factor $t^{56} t^{-56}$). By Lemma~\ref{lem:grassmann-gaussian} with $K = L = \emptyset$ and $\sg_{112} = 1$, $\pf(\Mcal_0) = F$. (iii) is Lemma~\ref{lem:bosonic-data}(b), (c) after dividing the right components of
the mean by $t$ and the right rows and columns of $\Sigma$ by $t$. (iv) Each of the $2|M|$ singleton
variables carries $\varepsilon^{1/2} = t^{-1/2}$.
\end{proof}

\subsubsection{Bosons first}\label{subsec:bosons-first}

Let $V(\varepsilon, Z)$ be the sum of all normalised singleton rows of both sides ($Z = (w, w'/t)$, the right
rows including $(-1)^{(s+f)/2}$ and $z$). It is a polynomial in $\varepsilon$ whose coefficients are even elements of
the Grassmann algebra of the $14$ singletons and $224$ high fermions, and it is affine in $Z$ (every
singleton row has $h \le 1$). Write $V = a(\varepsilon) + J(\varepsilon)^T Z$.

\begin{proposition}\label{prop:boson-step}
The normalised high bosonic contraction of $\exp(V)$ is $\exp(S(\varepsilon))$ with
\begin{equation}\label{eq:effective-action}
  S(\varepsilon) = V(\varepsilon, \nu) + \varepsilon\, \eta^T J(\varepsilon) + \frac{\varepsilon}{2} J(\varepsilon)^T \Sigma_0 J(\varepsilon).
\end{equation}
$S$ is a polynomial in $\varepsilon$ of degree at most $4$; it is at most quadratic in the high fermions, and
its high-fermion quadratic part has the form $\frac{\varepsilon}{2} \Psi^T \Delta \Psi$, where every entry of $\Delta$ has
singleton degree $2$, and $\Delta$ vanishes outside the $56 + 56$ high fermions of the three-element sets.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:bosonic-gaussian} (over the commutative ring of even Grassmann elements) the normalised
contraction is the Wick functional with mean $m = \nu + \varepsilon \eta$ and covariance $C = \varepsilon \Sigma_0$, and for an
affine exponent $E[\exp(a + J^T Z)] = \exp(a + J^T m + \frac12 J^T C J)$, which is \eqref{eq:effective-action}. Degrees, from
Lemma~\ref{lem:normalised-variables}(i) and Lemma~\ref{lem:singleton-rows}(ii): a left row has $\varepsilon$-order $a_L \le 2$ and a right row $a_R \le 4$; a row
containing a high boson has order at most $1$ on the left and at most $2$ on the right.
The term $\varepsilon\, \eta^T J$ has order at most $1 + 2 = 3$. The covariance term has order at most $1$ plus the
orders of the two gradients: left-left $\le 1+1+1$, right-right $\le 1+2+2 = 5$, cross $\le 1+1+2 = 4$. A right-right term of
order $5$ needs two right rows with a boson and four singletons each, that is, eight right singletons, whereas only seven are
available. $S$ has degree $\le 4$ in $\varepsilon$. By Lemma~\ref{lem:singleton-rows}(iv) a row with two high fermions is of
type $1+1+3+3$ and a row with a high boson and a high fermion of type $1+3+4$; their gradient products
give exactly one factor $\varepsilon$ through $\Sigma_0$, and their high fermions are three-sets. Hence the high-fermion
quadratic part is $\frac{\varepsilon}{2} \Psi^T \Delta \Psi$ with $\Delta$ of singleton degree $2$, supported on the three-set fermions.
\end{proof}

\subsubsection{Fermions second}\label{subsec:fermions-second}

Order the Grassmann variables as $(\theta, \theta', \Psi)$ with $\Psi = (\psi, \psi')$ ($224$ entries), and
bring every term of $S$ into this order (a term written as left variables followed by right
variables, with $f_L$ left high fermions and $s_R$ right singletons, acquires the sign
$(-1)^{f_L s_R}$). Then
\[
  S = B(\varepsilon, \Theta) + s(\varepsilon, \Theta)^T \Psi + \frac{\varepsilon}{2} \Psi^T \Delta \Psi,
\]
with $B$ even and $s$ odd in the $14$ singletons $\Theta = (\theta, \theta')$.

\begin{proposition}\label{prop:fermion-step}
Put $X = \Mcal_0^{-1} \Delta$. Then $X$ has singleton degree $2$, $X^8 = 0$, and
\[
  [\Psi_{\mathrm{top}}] \exp\bigl( \tfrac12 \Psi^T \Mcal_0 \Psi + S \bigr) = F \exp\bigl( \Ecal(\varepsilon, \Theta) \bigr),
\]
\begin{equation}\label{eq:effective-action-fermions}
  \Ecal = B + \frac12 \sum_{k=0}^6 (-\varepsilon)^k s^T X^k \Mcal_0^{-1} s
  + \frac12 \sum_{k=1}^7 \frac{(-1)^{k+1}}{k} \varepsilon^k \tr(X^k),
\end{equation}
where $[\Psi_{\mathrm{top}}]$ is the coefficient of $\psi_1 \cdots \psi_{112} \psi'_1 \cdots \psi'_{112}$ (taken to the right of the
singletons).
\end{proposition}

\begin{proof}
With $M = \Mcal_0 + \varepsilon \Delta$ (entries in the commutative ring of even singleton polynomials)
the Grassmann Gaussian integral with odd sources $s$ (anticommuting with $\Psi$) is
$[\Psi_{\mathrm{top}}] \exp(\frac12 \Psi^T M \Psi + s^T \Psi) = \pf(M) \exp(\frac12 s^T M^{-1} s)$ (Wick's theorem with sources, compare \cite[Theorem~A.15(a)]{CSS}), by the change of
variables $\Psi \mapsto \Psi - M^{-1} s$ (check of the sign: for $M = \begin{psmallmatrix} 0 & m\\ -m & 0 \end{psmallmatrix}$ both sides equal
$m - s_1 s_2$). Since $\Delta$ has singleton degree $2$ and there are $14$ singletons, $X^8 = 0$ and
$M^{-1} = \sum_{k \le 7} (-\varepsilon X)^k \Mcal_0^{-1}$; the terms with $k = 7$ in the source term have singleton
degree $16$ and vanish. $\pf(M)/\pf(\Mcal_0)$ is the square root with constant term $1$ of
$\det(I + \varepsilon X) = \exp(\tr \log(I + \varepsilon X))$, and $2$ is invertible, which gives the trace term.
Finally $\pf(\Mcal_0) = F$ (Lemma~\ref{lem:normalised-variables}(ii)).
\end{proof}

\subsubsection{The point formula}\label{subsec:point-formula}

Together with the Berezin form of Lemma~\ref{lem:berezin}, the two steps give the shift coefficients of $P^*$ at a point.

\begin{theorem}\label{thm:point-formula}
Let $p > 7$ be prime, and let $(z, r) \in \F_p^5$ with $\beta(z) \ne 0$ and $F(z, r) \ne 0$. For
an exact mask $M \subseteq \{1, \dots, 7\}$ let $\theta_M \theta'_M$ be the ordered product of the $\theta_a$, $a \in M$,
followed by the $\theta'_a$, $a \in M$. Then, with $\Ecal$ from \eqref{eq:effective-action-fermions} (computed with the data of the
normalised rows at this point) and for $0 \le d \le 7$,
\begin{equation}\label{eq:point-formula}
\begin{split}
  C_d(z, r) = \beta^{14} F \sum_{M:\, |M| \ge d} &\omega^{7-|M|} (-1)^{|M|(|M|-1)/2}\\
  &\cdot [\varepsilon^{|M|-d}]\, [\theta_M \theta'_M] \exp\bigl( \Ecal(\varepsilon, \Theta) \bigr),
\end{split}
\end{equation}
where $\exp(\Ecal)$ is expanded modulo $\varepsilon^8$; it is a finite sum, since every term of $\Ecal$ has
positive even singleton degree, so the exponential series stops after the seventh power.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:berezin} applied to all $119 + 119$ Grassmann variables (the rows are even, and $\rho$ is a ring
homomorphism on even elements), with the order $x = (\theta, \psi)$, $y = (\theta', \psi')$, the exact mask $M$ part of the
pairing of $e^{tP_c}$ and $e^{uQ_c}$ is obtained from $e^{tP_c(x)} e^{u \rho(Q_c)(y)} \prod_b (1 + \psi_b \psi'_b) \prod_{a \notin M}
\theta_a \theta'_a$, with the high bosons contracted (the contraction is linear over the even
Grassmann coefficients and commutes with taking coefficients). Reordering the top monomial from
$(\theta, \psi, \theta', \psi')$ to $(\theta, \theta', \psi, \psi')$ costs $(-1)^{112 \cdot 7} = 1$, and the global
sign splits as $(-1)^{119 \cdot 118/2} = (-1)^{7 \cdot 6/2} (-1)^{112 \cdot 111/2} (-1)^{7 \cdot 112}$, whose last two
factors are $1$; the factor $(-1)^{7 \cdot 6/2}$ together with \eqref{eq:berezin-mask} for $n = 7$ gives $(-1)^{|M|(|M|-1)/2}$. The
singleton-free parts give $\beta^{-35} e^{E_0}$ (Lemma~\ref{lem:bosonic-data}) and the base fermion Gaussian. Normalising
as in Lemma~\ref{lem:normalised-variables} and using Propositions~\ref{prop:boson-step} and~\ref{prop:fermion-step}, the coefficient of $\theta_M \theta'_M$ in the
original variables equals $\beta^{-35} e^{E_0} F\, t^{|M|} [\theta_M \theta'_M] \exp(\Ecal(1/t))$. Hence
$C_M(\Lambda(\mathbf r)) = \beta^{-35} e^{E_0} F\, t^{|M|} T_M(1/t)$ with $T_M(\varepsilon)$ the signed coefficient, so
$\Pi_M(t, z/t) = \beta^{2|M|} F\, t^{|M|} T_M(1/t)$ and, by Definition~\ref{def:prefactor}, $P^*(t, z/t) = \beta^{14} F
\sum_M \omega^{7-|M|} t^{|M|} T_M(1/t)$. Taking the coefficient of $t^d$ gives \eqref{eq:point-formula}. All identities hold
in the ring $\Z[1/210][z, r, 1/\beta, 1/F]$ and therefore after reduction modulo $p$ and evaluation at
a point where $\beta$ and $F$ are units.
\end{proof}

\subsection{Degree bounds}\label{sec:degree-bounds}

To reconstruct the polynomials $\widehat R_d$ from point values one needs a priori bounds on their degrees
in $z$ and in the $\lambda_i$. In $z$, $\deg_z C_d \le 77 - d$ and $\deg_z \widehat R_d \le 77 - d$ by Proposition~\ref{prop:prefactor}(c); the
bounds in the radii follow from the expansion \eqref{eq:finite-expansion}.

\begin{proposition}\label{prop:degree-bounds}
For $0 \le d \le 7$ and $M \subseteq \{1, \dots, 7\}$:
\begin{enumerate}[label=(\alph*)]

\item $\deg_{r_i} \Pi_M \le 20 + 2|M|$ for every $i$, hence $\deg_{r_i} C_d \le 34$ and $\deg_{\lambda_i} \widehat R_d \le 17 - \lceil d/2 \rceil$;
\item $\deg_r \Pi_M \le 56 + 3|M|$, hence the total degree of $C_d$ in $r$ is at most $76$ and $\deg_\lambda \widehat R_d \le 38 - 2d$.

\end{enumerate}
\end{proposition}

\begin{proof}
(a) Consider a term of \eqref{eq:finite-expansion}. In the Pfaffian minor an entry involving $r_i$ is an entry
$\Omega_{I,J}$ with $I \cup J$ the complement of the canonical pair $i$; there are $10$ such unordered
pairs $\{I, J\}$ on each side, and each occurs at most once in a matching, so the minor has $r_i$-degree at
most $20$. A row with $s$ singletons contributes, together with the Wick factor of its boson, at most $s$ to
the $r_i$-degree. There are three cases. Without a boson, the row coefficient contains each radius at most once. With a boson
and $s \ge 2$, the row and a Wick mean (a multiple of $\pf(Y_C)$ or $y_C$, Lemma~\ref{lem:bosonic-data}(c)) contribute at most $1$
each. With a boson and $s = 1$, the row is of type $1+3+4$ (Lemma~\ref{lem:singleton-rows}) and has no pair block, so only the mean
contributes. Covariances are radius-free. The rows of both sides use $2|M|$ singletons. Since
$\omega$ and $\beta$ are radius-free, $\deg_{r_i} C_d \le 20 + 14 = 34$; dividing by $T^d$ leaves $r_i$-degree $34 - d$, so
$\deg_{\lambda_i} \widehat R_d \le \lfloor (34 - d)/2 \rfloor = 17 - \lceil d/2 \rceil$.

(b) Give each singleton (on either side) the weight $3/2$, each three-set fermion the weight $1/2$
and each five-set fermion the weight $0$. In a term of \eqref{eq:finite-expansion} every Grassmann index
is covered exactly once, either by a row or by an edge of the matching. An edge has radius degree
at most the sum of the weights of its endpoints: $\Omega$-entries have degree $1 = 1/2 + 1/2$, three-set to
five-set entries and the identity edges have degree $0$. A row with its Wick mean has radius degree at most
$n_2 + 2 h_4 + h_6$ (a four-set mean is a multiple of a $4 \times 4$ Pfaffian, a six-set mean a pair variable),
which is at most $(3s + f_3)/2$, the weight of the row, by Lemma~\ref{lem:singleton-rows}(iii); a covariance is radius-free.
Summing, the degree is at most $2 \cdot 56 \cdot \frac12 + 2|M| \cdot \frac32 = 56 + 3|M| \le 77$. All radius exponents of $C_d$
have the parity of $d$, so its total degree is even, hence at most $76$; dividing by $T^d$ (degree $4d$) and passing to
$\lambda$ gives $38 - 2d$.
\end{proof}

\begin{remark}\label{rem:sharper-bounds}
Write $[d] = d - 2\lfloor d/2 \rfloor \in \{0, 1\}$. The computation of Section~\ref{sec:computation} works with $R_d = C_d/T^{[d]} = e_4^{\lfloor d/2 \rfloor} \widehat R_d$, for which (a) and (b) give
$\deg_{\lambda_i} R_d \le 17 - [d]$ and $\deg_\lambda R_d \le 38 - 2[d]$.
\end{remark}

\subsection{Radial moments and the contraction}\label{sec:radial-moments}

To evaluate $W_p$ on a polynomial given in elementary symmetric functions, one needs the integers
$\mathcal M(\alpha, k, l)$ modulo $p^2$ (Lemma~\ref{lem:weights-mod-p3}) for symmetric radial parts. Direct expansion of $\Delta^4$ is too slow for
degrees around $120$, but the moments satisfy a short recursion.

For $s \ge 0$ put $C_s = R_4(e_4^s) = \prod_{i=0}^3 (s+2i)!/(2i)!$, $\pi_s = C_{s+1}/C_s =
(s+1)(s+3)(s+5)(s+7)$, and $\chi_s(b, c) = R_4(e_4^s e_2^b e_3^c)/C_s$.

\begin{proposition}\label{prop:moment-recursion}
$\chi_s(0, 0) = 1$, and for $b \ge 1$, $c \ge 0$
\begin{multline*}
  2 \chi_s(b,c) = (3s+14+b+2c)(4s+26+2b+3c)\, \chi_s(b-1,c)\\
  + 3(b-1)\, \chi_s(b-2,c+1) + 4c\, \pi_s \chi_{s+1}(b-1,c-1),
\end{multline*}
and for $c \ge 1$
\begin{multline*}
  6 \chi_s(0,c) = (2s+c+5)(3s+2c+13)(4s+3c+25)\, \chi_s(0,c-1)\\
  + 2(c-1)\, \pi_s (16s+11c+88)\, \chi_{s+1}(0,c-2),
\end{multline*}
terms with a negative index being omitted. Moreover
\[
  R_4(e_1^a e_2^b e_3^c e_4^s) = C_s\, (4s+28+2b+3c)(4s+29+2b+3c) \cdots (4s+27+2b+3c+a)\, \chi_s(b, c).
\]
In particular every $R_4(e_1^a e_2^b e_3^c e_4^s)$ is $C_s$ times an integer combination divided only
by powers of $2$ and $3$, and the recursion can be run modulo any power of a prime $p > 3$ without
dividing by $C_s$.
\end{proposition}

\begin{proof}
Two identities hold for any number $r$ of radii. First, with $\Gamma_{k\ell} = \sum_i \lambda_i (\partial_i e_k)(\partial_i e_\ell)$, $e_0 = 1$ and
$e_q = 0$ for $q > r$,
\begin{equation}\label{eq:gradient-identity}
  \Gamma_{k\ell} = \sum_{j=0}^{k-1} (\ell - k + 2j + 1)\, e_{k-1-j}\, e_{\ell+j} \qquad (k, \ell \ge 0);
\end{equation}
indeed, with $E(x) = \prod_i (1 + x \lambda_i)$ one has $\sum_k (\partial_i e_k) x^k = x E(x)/(1 + x \lambda_i)$, so
$\sum_{k,\ell} \Gamma_{k\ell} x^k y^\ell = \sum_i \lambda_i\, \frac{x E(x)}{1 + x\lambda_i} \frac{y E(y)}{1 + y \lambda_i} =
\frac{xy}{x - y}\bigl(x E'(x) E(y) - y E'(y) E(x)\bigr)$ by partial fractions, and comparing coefficients gives
\eqref{eq:gradient-identity}. Second, let $w_s = e^{-e_1} e_r^s \Delta_r^4$ on the positive orthant and $E_s[g] = \int g w_s / \int w_s$.
Integrating $\sum_i \partial_i(\lambda_i (\partial_i e_k) f w_s) = 0$ (the factor $\lambda_i$ makes the boundary terms vanish), and using
$\sum_i \partial_i e_k = (r - k + 1) e_{k-1}$, $\sum_i \lambda_i \partial_i e_k = k e_k$ and
$\lambda_i \partial_i e_k - \lambda_j \partial_j e_k = (\lambda_i - \lambda_j)\, e_{k-1}^{(ij)}$ for the Vandermonde term, gives
\[
  k\, E_s[e_k f] = (r - k + 1)(s + 1 + 2(r - k))\, E_s[e_{k-1} f] + E_s\Bigl[ \sum_i \lambda_i (\partial_i e_k)(\partial_i f) \Bigr].
\]
Now take $r = 4$, so $E_s[g] = R_4(e_4^s g)/C_s$. The $e_1$ formula is \PI{Lemma~4.2} for the weight $w_s$. For $k = 2$,
$f = e_2^{b-1} e_3^c$, \eqref{eq:gradient-identity} gives $\Gamma_{22} = e_1 e_2 + 3 e_3$ and $\Gamma_{23} = 2 e_1 e_3 + 4 e_4$, and with
$E_s[e_1 g] = (28 + 4s + \deg g)\, E_s[g]$ and $E_s[e_4 g] = \pi_s E_{s+1}[g]$ this is the first recursion. For $k = 3$,
$f = e_3^{c-1}$ and $\Gamma_{33} = e_2 e_3 + 3 e_1 e_4$ give
$3 \chi_s(0,c) = (2s+c+5)\, \chi_s(1,c-1) + 3(c-1)\, \pi_s (4s+26+3c)\, \chi_{s+1}(0,c-2)$, and inserting the first
recursion for $\chi_s(1, c-1)$ gives the second. 
\end{proof}

The factorials in the coefficients of $H_\mu$ (Lemma~\ref{lem:moment-sum}(a)) can contain $p$. Most such terms vanish modulo $p$, and
for the others the radial weights modulo $p^2$ suffice.

\begin{lemma}\label{lem:weights-mod-p3}
Let $p > 7$ be prime, let $\mu = t^a u^b T^d \lambda^\alpha$ be a charge-balanced monomial as in Lemma~\ref{lem:moment-sum}, and let $j, l \ge 0$ with
$M + j + l \le p + 7$. The quotient $\mathcal M(\alpha, d+j, l)/(j!\,(j+d)!\,l!)$ is an integer by Lemma~\ref{lem:moment-sum}(b).
\begin{enumerate}[label=(\alph*)]
\item If $j + d \ge p$, then $p$ divides the quotient.
\item If $j + d < p$, write $l! = p^e u_l$ with $e = \lfloor l/p \rfloor \le 1$ and $u_l$ prime to $p$. Then $p^e$ divides $\mathcal M(\alpha, d+j, l)$ and
  \[
    \frac{\mathcal M(\alpha, d+j, l)}{j!\,(j+d)!\,l!} \equiv \frac{\mathcal M(\alpha, d+j, l)/p^e}{j!\,(j+d)!\,u_l} \pmod p,
  \]
  so $\mathcal M(\alpha, d+j, l)$ modulo $p^2$ suffices, and modulo $p$ if $l < p$. If $l \ge p$, then $M + j \le 7$.
\end{enumerate}
$G_q(k_1, k_2, k_3)$ modulo $p$ is obtained by repeated multiplication of power series by $(1 - 72z)$ and division by $(1 + 36z)$,
$(1 + 120z)$, which only needs the integer recursion $g_n \leftarrow g_n - c\, g_{n-1}$.
\end{lemma}

\begin{proof}
All of $j$, $j + d \le M + j$ and $l$ are at most $p + 7 < 2p$, so each of the three factorials contains $p$ at most once.
(a) Every exponent of $\lambda_i$ in $\lambda^\alpha e_4^{d+j} e_2^l$ is at least $d + j \ge p$, so each of the four factorials
in every term of $\mathcal M_4$ contains $p$, and $p^4 \mid \mathcal M(\alpha, d+j, l)$. As $j + d + l \le p + 7 < 2p$, the factorial $l!$ is then prime to
$p$, so the denominator contains $p$ at most twice. (b) Here $j!$ and $(j+d)!$ are prime to $p$, and the quotient is an integer, which
gives the divisibility and the congruence. If $l \ge p$, then $M + j \le p + 7 - l \le 7$.
\end{proof}

With these, $W_p$ of a charge-balanced polynomial is computed term by term. The polynomial is given as a list of blocks
\[
  c \cdot t^{d + q} u^q T^{[d]} e_1^{g_1} e_2^{g_2} e_3^{g_3} e_4^{g_4}, \qquad c \in \Z_{(p)},\ d \ge 0,\ g_4 \ge \lfloor d/2 \rfloor,
\]
and each block contributes through Lemma~\ref{lem:moment-sum}(a) and \eqref{eq:w-functional} modulo $p$. Since
$T^{[d]} e_4^{g_4} = T^d e_4^{g_4 - \lfloor d/2 \rfloor}$, the radial weight is
$\mathcal M(\cdot, d+j, l) = Z_4 R_4(e_1^{g_1} e_2^{g_2 + l} e_3^{g_3} e_4^{g_4 + \lceil d/2 \rceil + j})$, and $|\alpha|$ is replaced by
$g_1 + 2g_2 + 3g_3 + 4(g_4 - \lfloor d/2 \rfloor)$. The two terms of each shift $d \ge 1$ in \eqref{eq:shift-expansion} have the same diagonal part
(Theorem~\ref{thm:moment-identity}(a)), hence the same series $H$ and the same value of $W_p$. Therefore
\begin{equation}\label{eq:sector-sum}
    W_p(P^*) = \rho_0 + \rho_1 + \dots + \rho_7, \qquad \rho_0 = W_p(\widehat R_0), \qquad \rho_d = 2 W_p(t^d T^d \widehat R_d) \quad (d \ge 1).
\end{equation}
Moreover $W_p$ only depends on the symmetrisation of each $\widehat R_d$ over $S_4$ acting on $\lambda$, since $R_4$
is symmetric.

\subsection{The computation}\label{sec:computation}

For each of the ten primes $p = 113, 139, \dots, 337$ I computed $W_p(P^*)$ in these three steps. All arithmetic is exact, in $\F_p$
for the evaluation, the reconstruction and the contraction, with the radial weights in $\Z/p^3$, although Lemma~\ref{lem:weights-mod-p3} shows that $p^2$ suffices.

\subsubsection{What is computed}\label{subsec:what-is-computed}

The computation and the stored blocks use $R_d$ of Remark~\ref{rem:sharper-bounds} instead of $\widehat R_d$. Thus $\rho_0 = W_p(R_0)$ and $\rho_d = 2 W_p(t^d T^{[d]} R_d)$ for $d \ge 1$ in \eqref{eq:sector-sum}, and it suffices to know, for
$d = 0, \dots, 7$, the symmetrisation
\[
  \Rsym_d(z, \lambda) = \frac14 \sum_{i=1}^4 R_d(z, \lambda \text{ with } \lambda_1 \text{ and } \lambda_i \text{ exchanged}) \pmod p
\]
(the marking $0$ lies in the first canonical pair). It is symmetric under $S_4$ (Proposition~\ref{prop:prefactor}(d)), and by
Remark~\ref{rem:sharper-bounds} it has $\deg_z \le 77 - d$, $\deg_{\lambda_i} \le 17$ and $\deg_\lambda \le 38$.

\subsubsection{Points, evaluation and reconstruction}\label{subsec:points}

The grid has $80$ values of $z \in \F_p^\times$ with $\beta(z) \ne 0$ and $h(z) \ne 0$, $78$ for interpolation and two withheld for
control, and for each $z$ $18$ radii (with distinct squares) such that every radial point used is regular, $d_i \ne 0$ and
$g_j \ne 0$ (Lemma~\ref{lem:fermionic-base}). A key is $(x; y_1 \le y_2 \le y_3)$ with entries $\le 17$ and sum $\le 38$; its point is
$(z, r_x, r_{y_1}, r_{y_2}, r_{y_3})$, with $r_x$ in the marked pair. There are $13468$ keys, and since $R_d$ is symmetric in its last
three arguments they give the marked values at all ordered $4$-tuples of nodes with sum $\le 38$. In all I evaluated
$80 \cdot 13468 = 1\,077\,440$ points by Theorem~\ref{thm:point-formula}, with a multithreaded C++ program, in about $90$ CPU hours
for all ten primes.

The evaluation ran modulo the two products $113 \cdot 139 \cdot 181 \cdot 199 \cdot 211 \cdot 241 \cdot 283 \cdot 293 =
2385494660287341877$ and $317 \cdot 337 = 106829$, which suffices since $W_p$ depends only on $P^*$ modulo $p$. A point with a pivot
that was not a unit modulo one of the primes was recomputed for that prime alone, and a node radius divisible by $p$ was
replaced and every key using it evaluated again. For each prime the data therefore form the complete lower-set grid of
Lemma~\ref{lem:lower-set-interpolation}.

For fixed $d$ and $z$ and node indices $a, b, c, e$ with $a + b + c + e \le 38$ put
\[
  V_d(a, b, c, e) = \frac{C_d(r_a; r_b, r_c, r_e) + C_d(r_b; r_a, r_c, r_e) + C_d(r_c; r_a, r_b, r_e) + C_d(r_e; r_a, r_b, r_c)}
                         {4\, (r_a r_b r_c r_e)^{[d]}},
\]
where $C_d(r_x; \cdot)$ is the computed value with $r_x$ in the marked pair. Then $V_d(a, b, c, e) = \Rsym_d(z, \lambda_a, \lambda_b, \lambda_c, \lambda_e)$,
and the following lemma with the lower set $\mathcal A = \{\alpha \in \N^4 : \alpha_i \le 17,\ |\alpha| \le 38\}$ recovers $\Rsym_d(z, \cdot)$.

\begin{lemma}\label{lem:lower-set-interpolation}
Let $\mathcal A$ be a finite lower set in $\N^4$, and let $x^{(i)}_0, x^{(i)}_1, \dots$ be distinct nodes in a field for each
coordinate $i$. Every polynomial $f$ with monomial support in $\mathcal A$ is determined by its values at the points
$x_\alpha = (x^{(1)}_{\alpha_1}, \dots, x^{(4)}_{\alpha_4})$, $\alpha \in \mathcal A$, and its coefficients in the Newton basis
$N_\alpha(x) = \prod_i \prod_{r < \alpha_i} (x_i - x^{(i)}_r)$ are obtained by one-variable divided differences along each axis.
\end{lemma}

\begin{proof}
Since $N_\alpha$ is $x^\alpha$ plus monomials $x^\beta$ with $\beta < \alpha$ and $\mathcal A$ is a lower set, the $N_\alpha$,
$\alpha \in \mathcal A$, span the same space as the $x^\alpha$. The rest is Newton interpolation on a lower set of nodes
\cite[Theorems~2, 5 and~6, Section~3.4]{Neidinger}; the nodes there are real, but the proofs use only that the nodes are
distinct in each coordinate.
\end{proof}

The coefficients of the monomial symmetric functions were then interpolated in $z$, compared with the two withheld
values, and converted to elementary blocks $c\, z^q e^\gamma$ with $c \in \F_p$. These blocks were contracted as in Section~\ref{sec:radial-moments}.
Reconstruction and contraction take a few minutes per prime.

\subsubsection{Sector values}\label{subsec:family-run}

The sector values $\rho_d$ of \eqref{eq:sector-sum}, the number of elementary blocks, and their sums $W_p(P^*)$ with the residues of
Section~\ref{sec:proof-main}:

\begin{center}
\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{rrr*{8}{r}rr}
\toprule
$p$ & $n$ & blocks & $\rho_0$ & $\rho_1$ & $\rho_2$ & $\rho_3$ & $\rho_4$ & $\rho_5$ & $\rho_6$ & $\rho_7$ & $W_p(P^*)$ & $D_n/p^3$\\
\midrule
$113$ & $120$ & $461690$ & $26$ & $15$ & $62$ & $20$ & $22$ & $60$ & $2$ & $7$ & $101$ & $100$\\
$139$ & $146$ & $462683$ & $59$ & $135$ & $23$ & $88$ & $50$ & $30$ & $137$ & $78$ & $44$ & $12$\\
$181$ & $188$ & $463527$ & $71$ & $104$ & $65$ & $165$ & $150$ & $9$ & $136$ & $98$ & $74$ & $160$\\
$199$ & $206$ & $463658$ & $180$ & $29$ & $7$ & $94$ & $39$ & $101$ & $183$ & $40$ & $76$ & $44$\\
$211$ & $218$ & $463833$ & $157$ & $175$ & $155$ & $163$ & $198$ & $74$ & $153$ & $87$ & $107$ & $45$\\
$241$ & $248$ & $464099$ & $229$ & $181$ & $214$ & $188$ & $6$ & $139$ & $23$ & $160$ & $176$ & $40$\\
$283$ & $290$ & $464489$ & $42$ & $66$ & $118$ & $0$ & $87$ & $191$ & $107$ & $63$ & $108$ & $198$\\
$293$ & $300$ & $464465$ & $82$ & $259$ & $260$ & $282$ & $41$ & $163$ & $20$ & $0$ & $228$ & $118$\\
$317$ & $324$ & $464501$ & $41$ & $198$ & $45$ & $168$ & $100$ & $34$ & $275$ & $235$ & $145$ & $57$\\
$337$ & $344$ & $464602$ & $79$ & $81$ & $135$ & $302$ & $111$ & $209$ & $142$ & $307$ & $18$ & $152$\\
\bottomrule
\end{tabular}
\end{center}

\subsubsection{Controls}\label{subsec:controls}

All controls are exact and passed; (a) to (c) and (e) were run for every prime. They fall into five groups.
\begin{enumerate}[label=(\alph*)]
\item \emph{Known small moments.} Put $S_N(P) = (N!)^2\, [z^N]\, e^{5040 z} H_P(z)$; by Theorem~\ref{thm:moment-identity}(a),
  $S_N(P^*) = Z_4\, N!\, A(N)$. The reconstructed $P^*$ gives $S_N(P^*) \equiv (Z_4, 0, \dots, 0, -7 Z_4 D_8) \pmod p$ for
  $N = 0, \dots, 8$, as \PI{Proposition~2.2} and $A(8) = -7 D_8/8!$ \cite[Lemma~7.2(3)]{AT26} require (with $D_8 = 8!\, 7!\, U_8$,
  $U_8 = 6210846720$ \cite[Table~3]{SW12}); for $p = 113$ this is $(55, 0, 0, 0, 0, 0, 0, 0, 95)$. These are nine checks of the
  complete pipeline. Independently of the run, the radial evaluation of
  \PI{Lemma~4.1} was verified exactly for the invariants $p_1, p_1^2, p_2, p_1^3, p_1 p_2, p_3$ by expansion in the $56$ pair
  variables, and $C_j = R_4(e_4^j)$ of Section~\ref{sec:radial-moments} agrees with the Fischer norm of $\pf(Y)^j$ from the
  antisymmetric Cayley identity \cite[Theorem~2.3]{CSS}. The recursion of Proposition~\ref{prop:moment-recursion} agrees with the
  factorial formula for all $151$ moments with $s, a, b, c \le 3$ and $a + 2b + 3c + 4s \le 16$ (exact, modulo $2^{61} - 1$), and
  \eqref{eq:gradient-identity} holds at random points for $r \le 7$.
\item \emph{Consistency of reconstruction and contraction.} The withheld $z$-values agree with the interpolants. The
  reconstructed polynomials are $S_4$-symmetric, which tests the assembly and the interpolation only, since the averaging
  produces the symmetry. They satisfy the bounds of Remark~\ref{rem:sharper-bounds} and are divisible by $e_4^{\lfloor d/2 \rfloor}$
  (Proposition~\ref{prop:prefactor}(c)). In every term of $W_p$ of every block the radial weight is divisible by the power of
  $p$ in $j!\,(j+d)!\,l!$ (Lemma~\ref{lem:weights-mod-p3}), a test of the implementation of $W_p$.
\item \emph{The Gaussian matrix formula.} At two random points modulo each of the ten primes, the kernel
  $e^{5040 z + E_0} \beta^{-49} P^*$ assembled from the reconstructed blocks agrees with the symmetrised Gaussian matrix formula
  \PI{Theorem~A.1 and~Corollary~A.3} in every coefficient $t^a u^b$ with $a, b \le 3$, and with $\min(a, b) \le 1$, $\max(a, b) \le 9$.
\item \emph{Row data.} The bosonic data, the fermion bilinears and the singleton rows of the evaluator ($92$, $192$ and $1422$
  entries, with signs, normal order, radius exponents and orders in $z$) agree entry by entry with a second construction
  directly from \PI{Lemma~2.8}, which lists the blocks in a different order. Changing a sign or an order in that
  construction produces mismatches.
\item \emph{Source and prefactor.} With $C_7$ expanded from \eqref{eq:source-prefactor}, the numbers
  $(N!)^2 [z^N]\, e^{5040 z} H_{C_7}(z)$, with $H_{C_7}$ as in \PI{Section~6}, agree with $S_N(P^*)$ of (a) for
  $N \le 30$; the criterion \PI{Theorem~2.6} itself reproduces for $m = 3$ the known residues \PI{Section~7}.
\end{enumerate}
Control (d) tests the row data completely. The other conventions of Section~\ref{sec:point-evaluation} are tested through the
radial diagonal moments $S_N$, $N \le 8$, in (a) and through the low coefficients stated in (c). Control (e) tests the passage from $C_7$ to
$P^*$ independently of the point evaluation.

\subsubsection{Code and data}\label{subsec:code-data}

The repository of this paper, \url{https://github.com/totallyunknown/alon-tarsi-p-plus} (tag \texttt{p-plus-7-v1}), contains the
programs in the directory \texttt{p-plus-7/code} (C++17), with the grids of the computation, and in \texttt{p-plus-7/data} the reconstructed block files of all ten primes ($18$ MB compressed, with SHA-256
checksums). The three steps check different things:
\begin{center}
\small
\begin{tabular}{lll}
\toprule
command & checks & time\\
\midrule
\texttt{pplus7 contract} & block files $\to$ $\rho_d$, $W_p(P^*)$, $D_n/p^3$; controls (a), (b) & up to a minute per prime\\
\texttt{run}, \texttt{repair}, \texttt{prove} & point formula, grid, reconstruction $\to$ block files & about $90$ CPU hours\\
\texttt{rowcheck} & row data against \PI{Lemma~2.8} (control (d)) & under a second\\
\bottomrule
\end{tabular}
\end{center}
A fresh run of \texttt{pplus7 contract} on the published block files reproduces the table of Section~\ref{subsec:family-run}. The full
computation is reproduced by \texttt{pplus7 run}, \texttt{repair} and \texttt{prove} with \texttt{-{}-write-blocks} on the published grids,
which recompute the point values, reconstruct the polynomials and write the block files; these can be compared with the archived
ones through their SHA-256 checksums (there is no separate comparison command).

\section{Proofs of the Gaussian lemmas}\label{sec:gaussian-proofs}

\begin{proof}[Proof of Lemma~\ref{lem:bosonic-gaussian}]
Both sides are formal power series in the entries of $K$ and $\ell$ whose coefficients are polynomials in those of $G$, so it suffices
to prove the identity for small complex $K$, $\ell$. With $w' = \bar w$, $C_b$ is the complex Gaussian expectation
$\pi^{-n} \int f(w, \bar w)\, e^{-\bar w^T w}\, dw$, since $\pi^{-n} \int w^\alpha \bar w^\beta e^{-\bar w^T w}\, dw = [\alpha = \beta]\, \alpha!$. The
exponent is $-\frac12 Z^T (J - K) Z + \ell^T Z$, with $(J - K)^{-1} = \Sigma$ and $\det(J - K) = \det(J) \det(I - JK)$; completing the
square and Wick's theorem \cite[Theorem~A.3]{CSS} give the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:berezin}]
Take monomials $x_J$ and $y_{J'}$. The top coefficient needs every $x_a$ and every $y_a$ once; the product
can only supply pairs $x_a y_a$ with $a$ outside $J$, so $J' = J$. Let $|J| = k$, $K$ the complement,
$|K| = m$. Now $\prod_{a \in K} x_a y_a = (-1)^{m(m-1)/2} x_K y_K$, $x_J y_J x_K y_K = (-1)^{km} x_J x_K y_J y_K$, and
$x_J x_K$, $y_J y_K$ are the ordered monomials times the same shuffle sign. Since
$n(n-1)/2 = k(k-1)/2 + m(m-1)/2 + km$, the top coefficient of $x_J y_J \prod_a (1 + x_a y_a)$ is
$(-1)^{n(n-1)/2} (-1)^{k(k-1)/2}$. With $\rho(y_J) = (-1)^{k(k-1)/2} y_J$ and $\langle x_J, x_J \rangle = 1$ this is the first
claim, and the same computation gives \eqref{eq:berezin-mask}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:grassmann-gaussian}]
Apply Lemma~\ref{lem:berezin} with $n = d$. The part of degree $k = |L| + 2q$ of $\psi'_L E(A')$ is $\psi'_L$ times the part
of degree $2q$ of $E(A')$, and $k(k-1)/2 \equiv |L|(|L|-1)/2 + q \pmod 2$; so $\rho(\psi'_L E(A')) = \sg_{|L|}\, \psi'_L E(-A')$.
Moreover $E(A)(x)\, E(-A')(y) \prod_a (1 + x_a y_a) = E(\Mcal)(x, y)$, because the three factors are even and
commute and the exponents add up to $\frac12 (x, y)^T \Mcal (x, y)$. Hence the pairing is $\pm$ the top
coefficient of $x_K y_L E(\Mcal)(x, y) = \sum_S \pf(\Mcal_S)\, x_K y_L (x, y)_S$, and only $S$, the complement of
$K \cup (d + L)$, contributes, with the sign of the reordering of $x_K y_L (x, y)_S$ into the top monomial. For
$K = L = \emptyset$ the signs are $\sg_d$ and $1$.
\end{proof}

{\small\raggedright

}

\begin{thebibliography}{10}

\bibitem{AT}
Noga Alon and Michael Tarsi.
\newblock Colorings and orientations of graphs.
\newblock {\em Combinatorica}, 12(2):125--134, 1992.
\newblock \href {https://doi.org/10.1007/BF01204715}
  {\path{doi:10.1007/BF01204715}}.

\bibitem{CSS}
Sergio Caracciolo, Alan~D. Sokal, and Andrea Sportiello.
\newblock Algebraic/combinatorial proofs of {C}ayley-type identities for
  derivatives of determinants and pfaffians.
\newblock {\em Advances in Applied Mathematics}, 50(4):474--594, 2013.
\newblock \href {https://doi.org/10.1016/j.aam.2012.12.001}
  {\path{doi:10.1016/j.aam.2012.12.001}}.

\bibitem{Lean4}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {L}ean 4 theorem prover and programming language.
\newblock In {\em Automated Deduction -- CADE 28}, volume 12699 of {\em Lecture
  Notes in Computer Science}, pages 625--635. Springer, 2021.
\newblock \href {https://doi.org/10.1007/978-3-030-79876-5_37}
  {\path{doi:10.1007/978-3-030-79876-5_37}}.

\bibitem{Drisko97}
Arthur~A. Drisko.
\newblock On the number of even and odd {L}atin squares of order $p+1$.
\newblock {\em Advances in Mathematics}, 128(1):20--35, 1997.
\newblock \href {https://doi.org/10.1006/aima.1997.1623}
  {\path{doi:10.1006/aima.1997.1623}}.

\bibitem{FM}
Benjamin Friedman and Sean McGuinness.
\newblock The {A}lon--{T}arsi conjecture: a perspective on the main results.
\newblock {\em Discrete Mathematics}, 342(8):2234--2253, 2019.
\newblock \href {https://doi.org/10.1016/j.disc.2019.04.018}
  {\path{doi:10.1016/j.disc.2019.04.018}}.

\bibitem{Glynn}
David~G. Glynn.
\newblock The conjectures of {A}lon--{T}arsi and {R}ota in dimension prime
  minus one.
\newblock {\em SIAM Journal on Discrete Mathematics}, 24(2):394--399, 2010.
\newblock \href {https://doi.org/10.1137/090773751}
  {\path{doi:10.1137/090773751}}.

\bibitem{Goel}
Dave Goel.
\newblock The {A}lon--{T}arsi (1992) conjecture: for $n > 2$, congruences
  modulo divisors of $(n!)^3$ can prove it only at {D}risko's orders.
\newblock Preprint hexagon:2611.01164, 2026.
\newblock URL: \url{https://hexagonmath.org/pdf/2611.01164v1}.

\bibitem{Janssen}
Jeannette C.~M. Janssen.
\newblock On even and odd {L}atin squares.
\newblock {\em Journal of Combinatorial Theory, Series A}, 69(1):173--181,
  1995.
\newblock \href {https://doi.org/10.1016/0097-3165(95)90115-9}
  {\path{doi:10.1016/0097-3165(95)90115-9}}.

\bibitem{AT26}
Nils Juenemann.
\newblock The {A}lon--{T}arsi conjecture at orders 26, 94 and 118.
\newblock Preprint, 2026.
\newblock URL: \url{https://hexagonmath.org/pdf/2611.01286v1}.

\bibitem{PartI}
Nils Juenemann.
\newblock A modular criterion for the {A}lon--{T}arsi conjecture at orders $p +
  m$.
\newblock Preprint hexagon:2612.00602, 2026.
\newblock URL: \url{https://hexagonmath.org/pdf/2612.00602v1}.

\bibitem{Neidinger}
Richard~D. Neidinger.
\newblock Multivariate polynomial interpolation in {N}ewton forms.
\newblock {\em SIAM Review}, 61(2):361--381, 2019.
\newblock \href {https://doi.org/10.1137/17M1124188}
  {\path{doi:10.1137/17M1124188}}.

\bibitem{SW12}
Douglas~S. Stones and Ian~M. Wanless.
\newblock How not to prove the {A}lon--{T}arsi conjecture.
\newblock {\em Nagoya Mathematical Journal}, 205:1--24, 2012.
\newblock \href {https://doi.org/10.1215/00277630-1543769}
  {\path{doi:10.1215/00277630-1543769}}.

\bibitem{mathlib}
{The mathlib Community}.
\newblock The {L}ean mathematical library.
\newblock In {\em Proceedings of the 9th ACM SIGPLAN International Conference
  on Certified Programs and Proofs (CPP 2020)}, pages 367--381. ACM, 2020.
\newblock \href {https://doi.org/10.1145/3372885.3373824}
  {\path{doi:10.1145/3372885.3373824}}.

\end{thebibliography}
\end{document}